\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=241mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.prime-orders-cyclotomic-values-fermat}{alphaXiv preprint}, 15 December 2026}
\title[Prime orders and Diophantine restrictions]{Prime orders in progressions, cyclotomic values\\ and generalized Fermat equations}
\hypersetup{pdftitle={Prime orders in progressions, cyclotomic values and generalized Fermat equations},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, X}}
\begin{document}
\begin{abstract}
We obtain restrictions on individual prime orders in several problems
arising from the consequences of Beal's conjecture. A weighted identity
bounds sparse subsets of fourth-full terms in primitive progressions
under a stated height hypothesis. Under rational $abc$, the number
of terms fourth-full outside any fixed finite set in a progression
of length $k$ is $O_\epsilon(k^{12/23+\epsilon})$, with the
set also fixed in the implied constant. A separate proof using
truncated Vojta on a product of projective lines gives a uniform
main term with a power saving for every multiplicity threshold
$m\ge2$. For $s$ arbitrary exceptional primes the error is
$O_{m,\epsilon}(e^{\epsilon s} k^{1/(m+1)+\epsilon})$, with the
power of $k$ best possible up to $\epsilon$ in this one-term formula.
If $s=O(\log k)$ every sufficiently long maximizing primitive
progression has step one. The proof uses an estimate for small
radicals outside a varying prime set. An unconditional dimension-two sieve
gives a squarefree coefficient with at most ten prime factors in a
quartic variant of Luca's question. We give a conductor classification
of seven-full values of $x^2+y^3$ with small prime support and a
conditional bound of seventeen for the smallest prime order without
a support condition. We compare the Frey representations at distinct
levels. Subject to explicit descent data we obtain a positive-density
set of additional local obstructions at exponent thirteen.
Finally, a descent with several primes above two treats $82$ cyclotomic
curves, including $30$ beyond the companion single-prime test,
and yields exact-order divisors of odd multiplicity.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, X}{Prime orders and Diophantine restrictions}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
What survives if the multiplicities of primes in a Diophantine problem
are allowed to vary independently? Three distinct answers occur here.
A weighted relation between any three positions in a progression controls
the density of indices with no small prime order. The conductor of an
elliptic curve allows an exhaustive search with a bound on the radical
of a sum. A local comparison on the Jacobian of a cyclotomic quotient
can force an odd valuation at an exact multiplicative order.
Throughout, a prime order in an integer means its valuation. We use
the term multiplicative order explicitly for the order of a residue class.

\subsection*{Relation to earlier and concurrent work}
There are two different comparisons for the Fermat results.
The classification of perfect powers in Hotta's
preprint~\cite[Theorem~1.4]{Hotta26} would cover the
perfect-power conclusion of~\cite{VI} at $n\ge14$.
A minimum prime order of $18$, however, allows the simultaneous
orders $18$ and $19$, so it need not even give a perfect power.
The catalogue and height inputs to the mixed-order bound are
retained here. Likewise the CM analysis at level $31$ in~\cite{PM31}
does not supply the analytic hypotheses of~\cite{R4}.

For the square calculation, the general test recovers all
$52$ indices in~\cite{VIII} and adds $29$. A separate calculation
at $r=31$ brings the total to $82$. The five failed tests leave the corresponding point sets
undetermined by this method. For the sieve in the quartic problem,
the range $2\le\Omega(P)\le10$ is deliberate. Its lower endpoint
distinguishes it from the prime-value construction of~\cite{IV}.

There is also an asymptotic distinction from~\cite{VII}.
For signed integer bases, Theorem~\ref{thm:manyflag} counts
different primes of odd multiplicity surviving a cutoff at
$\lfloor\alpha d\rfloor$. Combining several orders $2^i r$ gives the lower constant
$2(1-\alpha)$ when $\log |q|=o(d)$ and the largest flag
increment is at most $\alpha d$, for $1/2\le\alpha<1$.

Corollary~\ref{cor:constants} combines the revised
arguments of Articles VII and VIII to give at least
$3(1-\alpha)/2$ uniformly even for rapidly growing bases.
Theorem~\ref{sp:better} treats sparse subsets with an arbitrary
fixed set of exceptional primes. Theorem~\ref{thm:gridmain} uses the upper half of the
marked positions in absolute value to keep the height cost of
all numerators below that of one anchor.
Theorem~\ref{thm:Serror} improves the remainder by applying a
stronger radical estimate only to the tail of the factorization.
Theorem~\ref{thm:allstep} compares the leading constants uniformly
over the exceptional sets. The comparison of levels is now
proved using signs in four columns, independently of the larger
numerical tests.

\subsection{Proof strategy and dependencies}
The following sections can be read independently, except where an earlier
result is cited. The progression and quartic results share no
analytic input. The conductor argument and the level comparison meet
only in the explicit lower bounds for prime support. The final
application to flag counts uses the preceding rational-point theorem
only in the branch with a ramified prime factor.
\begin{itemize}[leftmargin=1.5em]
\item For Papers I and V \cite{I,V}, Theorem~\ref{sp:thm} gives two
conditional estimates. The hypotheses are alternatives.
\item For Paper IV \cite{IV}, Theorem~\ref{thm:luca10} is unconditional.
Its coefficient has at least two prime factors. The question with a
prime coefficient remains separate.
\item For Paper VI \cite{VI}, Theorem~\ref{thm:eight} uses the Cremona
enumeration \cite{Cr}. Theorem~\ref{thm:17} also needs two specified
height estimates. It improves the catalogue-free estimates for mixed orders in the revised Paper VI at the cost of enumeration. The perfect-power result of that paper already starts at $14$
under its hypotheses.
\item The simultaneous level result uses the prime-level assignment
of \cite{FNS}. Its growth corollary uses the analytic statements of
\cite{R4}. The prime-power extension records a separate newform condition.
The exponent-thirteen results depend on explicit descent computations
from \cite{J} and distinguish their use from any generation bound for
ideal classes.
\item For Papers VIII, III and VII \cite{VIII,III,VII}, we extend
the local comparison at two, then pass from rational points to
divisors of exact order and to flag counts. These results do not use
a spectral inequality or a conjectural perfect-power classification.
\end{itemize}
No conclusion here requires treating a formal proof of the
three-power assertion as a proof of a spectral height comparison.
The estimates on heights in this article are separate inputs.
All logarithms are natural. Finite decimals in bounds stand for exact
rationals. When a minimum is taken over primes dividing an integer, we
use the positive prime divisors of its absolute value.

\subsection{Two mechanisms for bounded multiplicity}
For a nonzero integer $w$, a restriction on $\min_{p\mid w} v_p(w)$
can come from a bound on its radical or from a prime singled out by
its multiplicative order. In Sections~\ref{sec:sparse} and~\ref{sec:cond},
a large minimum forces an upper bound on a height. For a geometric
sum, parity at a prime of prescribed order is more useful. Such a
prime cannot disappear on multiplication by a product of factors
from earlier indices. Section~\ref{sec:oddorders} uses this observation
to handle a deletion threshold proportional to the length of a flag.
We retain a distinction between odd valuation and valuation one.

\section{Short blocks and low prime orders in sparse progressions}
\label{sec:sparse}
Articles I and V consider different constraints on the terms of an
arithmetic progression. We use an identity with unequal index gaps to
pass from a bound on a primitive sum to a count of individual indices.
The count allows arbitrarily sparse sets. It also applies when none
of the three chosen indices is the midpoint of the other two.

Let $k\ge4$, $d>0$, $(n,d)=1$ and $T_i=n+id$ for $0\le i<k$.
Both signs are allowed. Write $M=\max_i|T_i|$ and omit zero terms.
Fix an integer $m\ge4$. Call an index exceptional if there is no prime
$p>k$ for which $1\le v_p(T_i)<m$. Write $N_m$ for their number
and $Q_m$ for the number of terms that are $m$-full outside $\{2,3\}$.
An integer is $m$-full outside these primes if every positive prime
order at a prime $p\ge5$ is at least $m$.

\begin{theorem}\label{sp:thm}
In each row below set $a=2+3b$. The input from Article I is the
completion bound $Z\ll F(XYZ)^\eta$ for positive primitive sums
$X+Y=Z$, where $F(W)=\prod_{p\ge5,\ 1\le v_p(W)<4}p^{4-v_p(W)}$
and $\eta=37500/7187$.
\begin{center}
\begin{tabular}{lll}
\toprule
Input & Allowed $m$ & $b$\\
\midrule
Completion bound of Article I
 & $4$ & $3\eta=112500/7187$\\
Rational $abc$ & $m\ge4$ & any $b>(m-1)/(m-3)$\\
\bottomrule
\end{tabular}
\end{center}
Uniformly in $n,d,k$, with constants allowed to depend on the row,
$m$ and $b$, we have
\begin{equation}\label{sp:bounds}
 Q_m\ll k^{a/(a+m)},\qquad
 N_m\le 2+\frac{3b k\log k+O(k)}{\log M}.
\end{equation}
In particular the first row gives $Q_4\ll k^{0.925}$. Under rational
$abc$ one obtains $Q_4\ll_\epsilon k^{11/15+\epsilon}$.
\end{theorem}

The first bound concerns arbitrary positions in a progression.
Bajpai, Bennett and Chan~\cite{BBC} study
progressions formed entirely of powerful numbers, including the
conditional finiteness problem for primitive triples. The second bound treats arbitrary heights with an explicit error. The revised Article V also gives a stronger density result for large progressions.
For example, under rational $abc$ and $M\ge k^A$ with fixed $A>9$,
at least $(1-9/A-o(1))k$ indices have a prime $p>k$ of order one,
two or three. For $m=6$ the analogous proportion for orders at most
five is at least $1-5/A-o(1)$ for every fixed $A>5$.
Each such index furnishes a different prime, since a prime $p>k$
cannot divide two terms. Under either input for $m=4$, if
$\log M/\log k\to\infty$, the proportion for orders at most three
tends to one.

\subsection{An inequality for arbitrary triples}
Define the defect radical of a nonzero integer $W$ by
\[
 R_m(W)=\prod_{\substack{p\ge5\\1\le v_p(W)<m}}p .
\]
\begin{lemma}[Defect radical of a primitive sum]\label{lem:spdefect}
In each row of Theorem~\ref{sp:thm}, every coprime positive sum
$X+Y=Z$ satisfies
\begin{equation}\label{sp:abc}
 Z\ll R_m(XYZ)^b .
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:spdefect}]
For the first row, the completion multiplier of Article I satisfies
$F(W)\le R_4(W)^3$. For the second row use
\[
 \operatorname{rad}(XYZ)
 \le6(XYZ)^{1/m}R_m(XYZ)^{1-1/m}
 \le6Z^{3/m}R_m(XYZ)^{1-1/m}.
\]
In rational $abc$ choose the exponent $1+\epsilon$ sufficiently close
to one so that $(m-1)(1+\epsilon)/(m-3-3\epsilon)<b$.
In fact the second input gives
$Z^{m-3-3\epsilon}\ll_\epsilon R_m(XYZ)^{(m-1)(1+\epsilon)}$,
and the exponent on the left is positive for such a choice.
\end{proof}

\begin{lemma}[Three indices]\label{lem:sptriple}
Assume \eqref{sp:abc}. Let $i<j<l$ with $T_iT_jT_l\ne0$, set
$H=l-i$ and write $R=R_m(T_i)R_m(T_j)R_m(T_l)$. Then
\begin{equation}\label{sp:triple}
 |T_j|\ll H^{2+3b}R^b,\qquad
 \max_{h\in\{i,j,l\}}|T_h|\ll H^{3+3b}R^b .
\end{equation}
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:sptriple}]
Put $g=(j-i,l-j)$, $u=(j-i)/g$, $v=(l-j)/g$.
The primitive part of
\[
             vT_i+uT_l=(u+v)T_j
\]
is a positive primitive sum after moving terms and changing signs.
Write $G$ for the common gcd of the three displayed integers, taken
positive, and $D=guv(u+v)$. Then $G\mid D$.
Indeed $u,v,u+v$ are pairwise coprime. If $p^e\mid G$ and $p\mid u$,
then $p^e$ divides $T_i,T_j$, so divides $j-i=gu$ by primitivity.
The other coefficients give the same argument with their opposite
gaps. If $p$ divides no coefficient it divides all three terms to
order at least $e$, whence $p^e\mid g$.

A prime not dividing $D$ retains its order and occurs in at most
one normalized term. Thus their product has defect radical at most
$D R_m(T_i)R_m(T_j)R_m(T_l)$.
The largest normalized term is at least $(u+v)|T_j|/G$.
As $H=g(u+v)$, we have $D\le H^3$ and $G/(u+v)\le guv\le H^2$.
Applying Lemma~\ref{lem:spdefect} to the normalized sum gives
\[
 |T_j|\le \frac{G}{u+v}Z,\qquad
 \max_{h\in\{i,j,l\}} |T_h|\le G Z,\qquad Z\ll (DR)^b .
\]
These inequalities prove both estimates.
\end{proof}

\subsection{Two counting arguments}
\begin{proof}[Proof of Theorem~\ref{sp:thm}]
Group the $Q_m$ selected indices in increasing order into
disjoint triples, leaving at most two unused. If $q=\lfloor Q_m/3\rfloor$
is positive, at least half have span at most $2k/q$,
since the sum of their spans is at most $k$. Their middle terms have
size $\ll (k/q)^a$ by \eqref{sp:triple}. Each absolute
value occurs at most twice. There are $O_m(X^{1/m})$ positive integers
up to $X$ that are $m$-full outside $\{2,3\}$. Indeed write each as
\[
 2^r3^s y^m\prod_{h=1}^{m-1}z_h^{m+h}
\]
by allocating each prime of order congruent to $h\ne0$ modulo $m$
once to $z_h$. Here $r,s\ge0$ account for $2,3$ separately,
and the allocation concerns only primes at least five. The remaining
nonnegative orders are divisible by $m$. Sum the bound for $y$ over the geometric series in
$r,s$ and the convergent series $\sum_{z\ge1}z^{-1-h/m}$.
Thus $q\ll(k/q)^{a/m}$, proving the first estimate.

For the second estimate partition the $N_m$ exceptional indices in
the same way, now writing $q=\lfloor N_m/3\rfloor$. All their defect
radicals are supported at primes at most $k$. Because each such prime
divides at most $k/p+1$ terms, their combined logarithmic cost is at most
\[
 \sum_{p\le k}(k/p+1)\log p\le \log(k!)+2\sum_{p\le k}\log p
                     \le k\log k+O(k)
\]
by the elementary Chebyshev bound. This counts each prime
once per index even at large order. No maximal-order indices need to
be deleted. The spans $H_r$ satisfy
$\sum_{r=1}^q\log H_r\le q\log(k/q)=O(k)$ if $q>0$.

For each triple take an index $j_r$ where the absolute value is
largest within that triple. The second estimate of
Lemma~\ref{lem:sptriple} bounds $|T_{j_r}|$. We claim
\[
 \sum_{r=1}^q \log(M/|T_{j_r}|)=O(k).
\]
If $d<M/(2k)$ then every term has absolute value at least $M/2$.
Otherwise the $s$th smallest nonzero absolute value among all
terms is at least $(s-1)d/2$ by spacing. None of the $j_r$ can
attain the minimum since three distinct terms cannot have the same
absolute value. Thus the sum is bounded by
$\sum_{s=1}^k\log(4k/s)=O(k)$ in the second case as well.
Summing the logarithms of the second estimate of
Lemma~\ref{lem:sptriple} gives
\[
 q\log M\le (3+3b)\sum_{r=1}^q\log H_r+
 b\sum_{\mathrm{exceptional}\ i}\log R_m(T_i)+O(k)
 \le bk\log k+O(k).
\]
Since $N_m\le3q+2$, this proves \eqref{sp:bounds}. For $m=4$
the first row gives $a/(a+4)=175937/190311<0.925$.
In the second row $b\downarrow3$ yields $a/(a+4)\downarrow11/15$.
\end{proof}

\subsection{A sharper sparse bound by separating one power}
Fix a finite set $S$ of primes, possibly empty, and write $Q_m(S)$
for the number of nonzero terms with every positive valuation outside
$S$ at least $m$. The method below keeps the step in the counting
argument. The comparison with arithmetic progressions of squares
in~\cite{BGP26} concerns a related use of polynomial height bounds.
Here individual prime exponents need not be multiples of a fixed
integer. Neither the five-term height assertion nor an extremal
classification of progressions of squares is used.

\begin{theorem}\label{sp:better}
For $m\ge4$ put
\[
 \beta_m=\max_{2\le s\le m}
          \frac{s-1}{sm+s(s-1)/2},\qquad
 \theta_m=\max\left\{\frac1m,
          \frac{2m\beta_m}{m-3+2m\beta_m}\right\}.
\]
Assuming rational $abc$, uniformly for primitive signed progressions,
\[
 Q_m(S)\ll_{m,S,\epsilon} k^{\theta_m+\epsilon}.
\]
In particular $Q_4(S)\ll_{S,\epsilon} k^{12/23+\epsilon}$.
Under the completion bound in Theorem~\ref{sp:thm} alone, for
$m=4$ one may instead take the exponent
$3a/(22+3a)+\epsilon$, with $a=2+9\eta$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{sp:better}]
We first give an unconditional estimate in a range
$X\le |T_i|<2X$ with $X\ge1$. Count the signs separately.
If $d>4X$ there is at most one term in this range. Otherwise write
\[
 |T_i|=C\prod_{j=0}^{m-1} y_j^{m+j},\qquad
 C=\prod_{p\in S}p^{v_p(T_i)} .
\]
A prime outside $S$ of order $am+j$ with $1\le j<m$ is placed
once in $y_j$ and $a-1$ times in $y_0$. Orders divisible by
$m$ go entirely to $y_0$. All variables are coprime to $d$.
There are $O_{m,S}((1+\log X)^{m+|S|})$ choices of $C$ and
dyadic boxes $Y_j\le y_j<2Y_j$ with $Y_j\ge1$ powers of two.

In one box put $P=\prod_j Y_j$ and $Y=\max_jY_j$.
Choose an index with $Y_j=Y$, and fix the other variables.
The remaining variable $y$ satisfies $y^{m+j}\equiv u\pmod d$
for a fixed unit $u$. For any fixed $h$ this congruence with
exponent $h$ has $O_{h,\epsilon}(d^\epsilon)$ roots. Indeed a
nonempty fibre is a coset of the kernel of taking $h$th powers
in the group of units. On an odd prime power the kernel has size
at most $h$ by cyclicity, and at two its size is at most $2h$.
The Chinese remainder theorem gives $2h^{\omega(d)}\ll_{h,\epsilon}
d^\epsilon$, by absorbing each sufficiently large prime separately.
This also covers $d=1$ with one residue class.

The admissible absolute values lie in an interval of length at most
$\min(X,kd)$. On the given box the derivative of the monomial in
$y$ is $\gg_m X/Y$ whenever its value belongs to $[X,2X)$.
The inverse interval therefore has length
$O_m(Y\min(1,kd/X))$. Counting in the residue classes gives at most
\[
 \ll_{m,\epsilon} d^\epsilon
 \left( P\min(1/d,k/X)+P/Y\right)
\]
tuples. Since $P\le(2X)^{1/m}$ the first term inside parentheses
is $O_m(k^{1/m})$, using $X\le k$ and $X>k$ separately.
For the second, order the $\log Y_j$ decreasingly as
$u_1\ge\cdots\ge u_m\ge u_{m+1}=0$.
The smallest weighted sum pairs them with increasing exponents, so
\[
 \begin{split}
 \log(P/Y)&=\sum_{s=1}^m(s-1)(u_s-u_{s+1})\\
 &\le\beta_m\sum_{s=1}^m(sm+s(s-1)/2)(u_s-u_{s+1})\\
 &\le\beta_m\sum_{j=0}^{m-1}(m+j)\log Y_j\le\beta_m\log(2X).
 \end{split}
\]
Absorbing logarithms and renaming the arbitrarily small exponent,
the count on this range is
\begin{equation}\label{sp:boxes}
 \ll_{m,S,\epsilon} X^\epsilon(k^{1/m}+X^{\beta_m}).
\end{equation}

Next take any three selected indices in the same range and use
$u,v,g,H,G,D$ from the triple argument. Set $C_0=uv(u+v)$.
If $p\mid G$ and $p\nmid g$ then $p\mid C_0$.
If also $p\notin S$, at least two of the three original terms are
divisible by $p$, since the three coefficients are pairwise coprime.
Both terms then contribute at least one copy of $p$ to
$|T_iT_jT_l|^{1/m}$. In particular
\begin{equation}\label{sp:jointcost}
 G\operatorname{rad}(C_0 T_iT_jT_l)
 \le \left(\prod_{p\in S}p\right)D |T_iT_jT_l|^{1/m}.
\end{equation}
Indeed a prime of $C_0$ not dividing $G$ is paid by $D/G$.
For a prime of $C_0$ dividing $G$, at least one coefficient is a
unit, hence an original term is divisible by the prime and pays
its radical outside $S$. All remaining primes are paid directly
by the terms or by $S$. This argument also treats primes dividing $g$.

The largest normalized summand is at least $(u+v)X/G$.
Applying rational $abc$ with exponent $1+\delta$ and using
\eqref{sp:jointcost}, $G\ge1$, $D/(u+v)\le H^2$ and $D\le H^3$,
we obtain
\[
 X^{1-3(1+\delta)/m}\ll H^{2+3\delta}.
\]
Consequently $X\ll H^A$ for every $A>2m/(m-3)$.
For the completion input use~\eqref{sp:triple} instead with
$m=4$, $A=a$ and all three defect radicals bounded in terms of $S$.
In either case the selected indices in the range form disjoint
triples after dropping at most two, giving a bound $O(1+kX^{-1/A})$.

It remains to justify summation over ranges even for unbounded $n,d$.
Apply~\eqref{sp:triple} to the full ordered list: every selected
term except the first and last has absolute value at most a fixed
power of $k$ times a constant. This uses the corresponding row
of Theorem~\ref{sp:thm}, with the primes of $S$ absorbed.
Only $O(1+\log k)$ dyadic ranges therefore matter and powers
$X^\epsilon$ can be absorbed in $k^\epsilon$ after decreasing the
initial exponent. For $X\le k^{A/(1+A\beta_m)}$ use~\eqref{sp:boxes}.
Above this threshold use the triple count. Let $A$ approach
$2m/(m-3)$ in the first case, choosing it once for the desired
final loss. For $m=4$ we have $\beta_4=3/22$, giving the two
asserted exponents.
\end{proof}

For a fixed finite set of exceptional primes, this bound is concerned
with sparse positions. For the different question of a positive
density of terms with no large prime of order one, the fixed-form
argument in the revised Article~V gives a stronger asymptotic estimate.

\subsection{Moving positions and a uniform asymptotic}\label{sec:movingpoints}
Chan~\cite{ChanI,ChanII} treats short intervals of full and powered
integers, including bounds under ordinary $abc$. The height step
in Cheng~\cite{BGP26} uses avoidance of an exceptional hypersurface
for squares. Here there is an independent coordinate for each index
difference. The divisor degrees give a spacing law strong enough
to retain the full main term for all steps. The extremal step for
squarefull numbers will differ from that for squares.

We isolate the classical input relevant to~\cite{Voj4,MVT}.
Neither the specialization nor the deductions below have been
formally checked. Write $h(a/b)=\log\max(|a|,|b|)$ in lowest terms.
\begin{hypothesis}\label{hyp:grid}
On $Y_r=(\mathbb P^1)^r$ with coordinates $x,u_1,\ldots,u_{r-1}$
take the reduced divisor
\[
 D_r=\{x=0\}+\{x=\infty\}+
       \sum_{j=1}^{r-1}\overline{\{x+u_j=0\}}.
\]
For each $\xi>0$, off a proper closed subset containing the boundary,
rational points satisfy the truncated Vojta inequality
\[
 h_{K_{Y_r}+D_r}\le N^{(1)}(D_r)+
       \xi\left(h(x)+\sum_j h(u_j)\right)+O_{r,\xi}(1).
\]
Here $N^{(1)}$ counts each prime of intersection with the reduced
boundary once, with weight $\log p$, on the product model over
the integers.
\end{hypothesis}
The graphs have bidegree $(1,1)$ in the indicated pairs.
At finite $x$ their equations have independent differentials in
the $u_j$ directions. At infinity use $s=1/x$ and $t_j=1/u_j$
for each incident graph. Their equations are $s+t_j=0$, transverse
to each other and to $s=0$. Thus the boundary has simple normal
crossings. The sum of the hyperplane classes is ample and
\[
 h_{K_{Y_r}+D_r}=(r-1)h(x)-\sum_j h(u_j)+O_r(1).
\]

\begin{lemma}[Local packing]\label{lem:packing}
Fix $0<\gamma<1$, $C\ge1$ and $0<\sigma<1-\gamma$.
Assume Hypothesis~\ref{hyp:grid} for some $r$ with
$[r(1-\gamma)-2]/(r-1)>\sigma$.
In $k$ positions of a primitive progression the number of nonzero
terms with $|T_i|\ge Y$ and
$\operatorname{rad}(T_i)\le C|T_i|^\gamma$ is
$O_{C,\gamma,\sigma,r}(1+kY^{-\sigma})$ for $Y\ge1$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:packing}]
In a block of $H$ positions mark the qualifying ones.
Take a nonzero polynomial $P$ vanishing on the affine part of the
exceptional set for fixed small $\xi$. For all but a bounded number
of anchors $a$ among the marks, $P(T_a/d,\boldsymbol u)$ is nonzero
as a polynomial. Indeed a nonzero coefficient of a monomial in
$\boldsymbol u$ is a polynomial in $x$ with only finitely many roots,
and $T_a/d=n/d+a$ is injective in $a$. Sort marks by absolute value,
breaking ties by index. For sufficiently many marks choose such an
$a$ in the upper half. Use only the disjoint lower half
to form the set of differences $i-a$. Choose $r-1$ distinct values
$u_j$ there avoiding the polynomial. Indeed multiply by the
Vandermonde and use that a nonzero polynomial cannot vanish on a
Cartesian power of a set larger than its degree in each variable,
by induction from the one-variable root bound.

Put $x=T_a/d$, $L=h(x)\ge\log Y$ by primitivity.
The $u_j$ are integral, so the reductions meeting $D_r$ are supported
on the divisors of $dT_a\prod_j T_{a+u_j}$. Each numerator has
absolute value at most $\exp L$, and $\log d\le L$. Hence
$N^{(1)}\le (1+r\gamma)L+r\log C$. We obtain
\[
 [r(1-\gamma)-2-\xi]L
     \le (1+\xi)(r-1)\log H+O_{r,\xi,C}(1).
\]
Choose $\xi$ so the coefficient ratio exceeds $\sigma$.
A block exceeding the fixed threshold must have $H\gg Y^\sigma$.
Partition into blocks of length $\lfloor cY^\sigma\rfloor$ with
$c>0$ small enough. Bounded $Y$ is trivial.
\end{proof}

\begin{corollary}[Powered integers]\label{cor:powered}
Under Hypothesis~\ref{hyp:grid} in all dimensions, for fixed
$0<\gamma<1$ and $C\ge1$ the number of nonzero positions with
$\operatorname{rad}(T_i)\le C|T_i|^\gamma$ is
$O_{\epsilon,C,\gamma}(k^{\gamma+\epsilon})$. The exponent
$\gamma$ cannot be decreased uniformly over primitive progressions.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:powered}]
Use Lemma~\ref{lem:packing} with $\sigma>1-\gamma-\epsilon$ above $k$.
Below $k$ each absolute value occurs at most twice and
\[
 \sum_{n\ge1}n^{-\delta}\operatorname{rad}(n)^{-1}
   =\prod_p\left(1+\frac1{p(p^\delta-1)}\right)<\infty
\]
for every $\delta>0$. Multiplying by $Ck^{\gamma+\delta}$ bounds
the count. For the lower bound use integers $2^j v$ with $v$ odd and
$k/2<2^jv\le k$. Choose the least $j$ with
$2^j\ge4k^{1-\gamma}$. Then $\operatorname{rad}(2^jv)\le2v\le k^\gamma/2$
and there are $\gg_\gamma k^\gamma$ such $v$ for large $k$.
\end{proof}

For $m\ge2$ let $\mathcal B$ consist of positive integers whose
exponent at each $p\in S$ lies in $[0,m-1]$ and whose other
exponents are zero or in $[m+1,2m-1]$. Absolute values counted by
$Q_m(S)$ are uniquely $Bv^m$, $B\in\mathcal B$, $v\ge1$.
Reduce each exponent modulo $m$, keeping one extra block of $m$
at a nonzero residue outside $S$. For $\beta>1/(m+1)$,
\begin{equation}\label{eq:bsum}
             \sum_{B\in\mathcal B}B^{-\beta}<\infty
\end{equation}
by the Euler product. For $\gcd(a,d)=1$ define
\[
 C_d(a)=d^{1/m-1}\sum_{\substack{B\in\mathcal B\\(B,d)=1}}
 \frac{\#\{v\bmod d:Bv^m\equiv a\bmod d\}}{B^{1/m}},
\quad
 W_d(t)= C_d(n)t_+^{1/m}-C_d(-n)(-t)_+^{1/m},
\]
where $t_+=\max(t,0)$ and the unique class counts once for $d=1$.
By the root estimate in Theorem~\ref{sp:better}, whose congruence
proof applies unchanged at $m=2,3$,
$C_d(a)\ll_{m,S,\epsilon}d^{1/m-1+\epsilon}$.

\begin{theorem}[Uniform main term]\label{thm:gridmain}
For each fixed $m\ge2$ and finite $S$, there is $\delta_m>0$
such that, under Hypothesis~\ref{hyp:grid} in a single sufficiently
large dimension depending only on $m$,
\[
 Q_m(S)=W_d(n/d+k-1)-W_d(n/d)+O_{m,S}(k^{1/m-\delta_m}).
\]
One may take $r=6m+8$ and $\delta_m=1/(16m^2)$.
In particular the sharp order is $k^{1/m}$ even with both signs
and unrestricted initial term and step.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:gridmain}]
Choose $0<\eta<1/m$, put $Y=k^{1+\eta}$ and take
$\sigma<1-1/m$ with $(1+\eta)\sigma>1-1/m$. Outside $[-Y,Y]$
the count is $O(1+kY^{-\sigma})$ by Lemma~\ref{lem:packing}
with $\gamma=1/m$ and $C=\prod_{p\in S}p$.
If $d>2Y$, at most one term remains and the full main term
is $O_\epsilon(k^{1/m}d^{1/m-1+\epsilon})$ by concavity on each
side of zero. This gives the desired saving.

For $d\le2Y$ intersect the real segment with endpoints $n,n+(k-1)d$
with $[0,Y]$, and repeat after negation. For a nonempty interval
$[A,H]$ on the positive side and each $B\le Y$ in $\mathcal B$
coprime to $d$, count positive $v$ in
$[(A/B)^{1/m},(H/B)^{1/m}]$ in each admissible class.
The error per class is at most two, including zero endpoints.
The main term per class is $(H^{1/m}-A^{1/m})/(dB^{1/m})$.
On the negative side use $-n$ in the congruence. The total rounding
error is $O_\epsilon(d^\epsilon Y^{1/(m+1)+\epsilon})$ by
\eqref{eq:bsum}. Extending the two series to all $B$ costs at most
the same, since the tail at $1/m$ is
$O_\epsilon(Y^{1/(m+1)+\epsilon-1/m})$.
Finally the omitted real segments above $Y$ have combined length
at most $kd$, and the derivative of $t^{1/m}$ there is
$O(Y^{1/m-1})$. Their main terms are
$O_\epsilon(d^\epsilon kY^{1/m-1})$.
All errors save a fixed power of $k$ for $\epsilon$ small,
since $(1+\eta)/(m+1)<1/m$. The two main terms give the displayed
difference. For the explicit choices take $\eta=1/(2m)$
and $\sigma=1-1/m-1/(6m)$. The hypothesis of
Lemma~\ref{lem:packing} holds because
$(1+1/m)/(r-1)<1/(6m)$. The savings from the large terms and
the rounding estimate before $\epsilon$ losses are
$(4m-7)/(12m^2)$ and $1/(2m(m+1))$, respectively.
The tail at the real endpoints saves $(m-1)/(2m^2)$ before those
losses. Each exceeds $\delta_m$, so a single sufficiently small
$\epsilon$ works. The first $k$ positive integers already contain
$\lfloor k^{1/m}\rfloor$ perfect $m$th powers.
\end{proof}

\begin{corollary}[Extremal squarefull step]\label{cor:extstep}
With the same input for $m=2$ and $S=\varnothing$, every primitive
progression maximizing the number of squarefull terms at sufficiently
large length has step one. The maximum is
\[
    \frac{\zeta(3/2)}{\zeta(3)}\sqrt{k}+O(k^{1/2-\delta_2})
\]
for positive terms and the same expression with $\sqrt{2k}$ in
place of $\sqrt k$ when signs are allowed and zero is ignored.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:extstep}]
Here $B=b^3$ with $b$ squarefree. Write
$C=\sum_b\mu^2(b)b^{-3/2}=\zeta(3/2)/\zeta(3)$.
If $\rho(d)$ is the number of square roots of one modulo $d$, then
\[
 C_d(a)/C\le
 \frac{\rho(d)}{\sqrt d}\prod_{p\mid d}(1+p^{-3/2})^{-1}.
\]
The right side is multiplicative. At $3$ the local factor is at
most $2/(\sqrt3+1/3)<.97$ and at every $p\ge5$ it is at most
$2/\sqrt5<.90$. At two the root counts for exponents $1,2,\ge3$
are $1,2,4$, respectively. Only $2^3$ has local factor above one,
and that factor is less than $1.046$. Hence a uniform gap follows
except possibly for $d=8,24$ and the identity $d=1$. For both
exceptional steps, admissible $b$ must satisfy $b\equiv a\bmod8$,
since odd squares are one and odd cubes equal their base modulo eight.
For $d=8$ at least one of $b=1,3$ is therefore lost and for $d=24$
at least one of $b=1,5$ is lost. Deduct respectively
$\sqrt2\,3^{-3/2}/C$ and $(8/\sqrt{24})5^{-3/2}/C$
from the preceding upper bound. Since $C<3$ by integral comparison,
both resulting ratios are bounded strictly below one.
The square-root difference on a one-sided segment is at most
$\sqrt{k-1}$ after normalizing the length. When crossing zero the
two square roots sum to at most $\sqrt{2(k-1)}$.
Step one attains the respective leading constants by starting at
one or centering at zero. The uniform power saving beats the gap
for all sufficiently large lengths.
\end{proof}
Primitivity matters. Multiplying every term $1,\ldots,k$ by
$(k!)^m$ gives $k$ full terms if a common factor is allowed.

\subsection{Small radicals with varying exceptional primes}\label{sec:movingS}

For a finite set $S$ of $s$ primes put
$\operatorname{rad}_S(y)=\prod_{p\mid y,\ p\notin S}p$ for $y\ne0$.
We now obtain constants independent of the sizes of the exceptional
primes, even when $s$ grows. The factor $Y^{-\tau}$ in
Theorem~\ref{thm:moveS} will distinguish the terms with a large
factor $B$ in the decomposition $Bv^m$. This distinction improves the
remainder in Theorem~\ref{thm:gridmain}.

Chan~\cite[Theorem~2]{ChanI} gives an unconditional estimate for
squarefull numbers in a residue class in an interval of length $y$
for moduli up to $y^{1-\alpha}$, $\alpha>0$ fixed.
For the condition $\operatorname{rad}(n)\le n^{1/\kappa}$, the
ordinary $abc$ bound in~\cite[Theorem~3]{ChanII} takes $\kappa>5/4$.
Here we use a product hypothesis, allow every $\kappa>1$, and
measure length in indices, with unrestricted step. We use the
selection argument of Goel~\cite[Lemma~2.4]{Gcontacts} and the
interpolation argument for shared primes in~\cite[Lemma~2.1
and \S3]{Jcontacts}. The corresponding general counting argument
for primitive sums appears in the appendix to~\cite{VI}.
We give the details here to exhibit the extra gain from the index
differences.

\begin{hypothesis}[Three marked points]\label{hyp:threepoints}
For each $r\ge1$ and $\xi>0$ there is a nonzero polynomial
$G\in\mathbb Q[U_1,\dots,U_r]$ such that rational
$u_j=a_j/c_j\ne0,1$ in lowest terms with $G(u_1,\dots,u_r)\ne0$
satisfy
\[
 (1-\xi)\sum_{j=1}^r h(u_j)
 \le \log\operatorname{rad}\left(\prod_{j=1}^r
           a_j c_j(c_j-a_j)\right)+O_{r,\xi}(1).
\]
\end{hypothesis}
This is the truncated product inequality for the boundary
$\{0,1,\infty\}$ in every coordinate, with each prime counted
only once over all coordinates. As for Hypothesis~\ref{hyp:grid},
we state the needed input explicitly.

\begin{lemma}[Selection by rank]\label{lem:selectS}
Let $N\ge1$ objects have positive heights $H_i$ and finite sets $E_i$
of primes with $w(E_i)=\sum_{p\in E_i}\log p\le H_i$.
Let $R$ be the rank over $\mathbb Q$ of the matrix
$(\mathbf 1_{p\in E_i})_{i,p}$. For $0<\lambda<1/2$ there is
a nonempty set of objects $I$ such that
\[
 |I|\ge(\lambda/2)(1-\lambda)^R N,\qquad
 w\Big(\bigcup_{i\in I}E_i\Big)\le(2/\lambda)\min_{i\in I}H_i .
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:selectS}]
Following~\cite[Lemma~2.4]{Gcontacts}, whenever a nonzero column
is supported on fewer than a proportion $\lambda$ of the remaining
rows, delete those rows. The row span drops in dimension since
it is restricted to the kernel of a nonzero coordinate functional.
After at most $R$ deletions, $M\ge(1-\lambda)^R N$ rows remain.
Order them by height and let $I$ consist of the last
$\lceil\lambda M/2\rceil$ rows. In the initial segment up to and
including the first row of $I$, every surviving prime occurs at
least $\lambda M/2$ times. The total weight of this segment, summed
with multiplicity across rows, is at most $M\min_{i\in I}H_i$.
Dividing by $\lambda M/2$ proves the bound.
\end{proof}

\begin{theorem}[Local estimate with a variable support]\label{thm:moveS}
Assume either Hypothesis~\ref{hyp:threepoints} or
Hypothesis~\ref{hyp:grid} in all dimensions. Fix
$0<\gamma<1$, $0\le\tau\le\gamma$, $0<\theta<1-\gamma+\tau$,
$C\ge1$ and $\epsilon>0$. For $Y\ge1$ mark the indices satisfying
\begin{equation}\label{eq:markS}
 |T_i|\ge Y,\qquad
 \operatorname{rad}_S(T_i)\le C|T_i|^\gamma Y^{-\tau}.
\end{equation}
Write $R$ for the rank of the incidence matrix between the marked
indices and the divisors $p\in S$ of their terms. Uniformly in
$n,d,k,Y,S$, the number of marks is
\[
 \ll_{\gamma,\tau,\theta,C,\epsilon}
        e^{\epsilon R}(1+kY^{-\theta}),\qquad R\le s .
\]
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:moveS}]
Set $\rho=1-\gamma+\tau-\theta>0$ and
$\Delta=\min(1-\gamma,\rho)>0$. Take a block of at most
$\lfloor Y^\theta\rfloor$ positions. For bounded $Y$ its length
is bounded, so we may suppose $Y\ge2$. If it has marks, apply
Lemma~\ref{lem:selectS} to them with $H_i=\log|T_i|$ and
$E_i=\{p\in S:p\mid T_i\}$. Choose $\lambda$ so that
$-\log(1-\lambda)<\epsilon$. The block rank is at most $R$.
It suffices to bound $|I|$ by a constant depending only on the
displayed parameters. Put $E=\bigcup_{i\in I}E_i$.

Under Hypothesis~\ref{hyp:threepoints}, choose $a\in I$ with
$A=|T_a|$ maximal. If $|I|\ge2$ then $d\le2A$. For $i\ne a$ in
$I$ form $u_i=T_i/T_a$ and $g_i=\gcd(T_i,T_a)$. Primitivity
gives $\gcd(g_i,d)=1$, so $g_i\mid i-a$. In particular
\[
 h_i=h(u_i)=\log(A/g_i)\ge(1-\theta)\log A .
\]
The common set $F$ consisting of $E$ and the prime divisors of
$dT_a$ has weight at most $(2/\lambda+2)\log A+\log2$.
Outside $F$, the radical of the three entries for $u_i$ divides
the product of $\operatorname{rad}_S(T_i)$ and $|i-a|/g_i$.
Its logarithm is at most
\[
 \log C+\gamma\log A+(\theta-\tau)\log Y-\log g_i
 \le \log C+(1-\Delta)h_i .
\]
Indeed $\gamma+\max(0,\theta-\tau)=1-\Delta$ and $g_i\ge1$.
Choose $\xi=\Delta/2$ and $r$ with
$r(\Delta/2)(1-\theta)>2/\lambda+2$. Any $r$-tuple from these
ratios outside $G=0$ forces
\[
 \tfrac{\Delta}{2}\sum_{j=1}^r h_{i_j}
     \le (2/\lambda+2)\log A+O_{r,C,\xi}(1).
\]
This bounds $A$, hence the number of distinct terms. Otherwise
$G$ vanishes on the entire Cartesian power of the ratios.
A nonzero polynomial of individual degrees at most $D$ cannot
vanish on a Cartesian power of a set of more than $D$ elements,
by applying the univariate root bound to one variable at a time.
The ratios are distinct, so this too bounds $|I|$.

Under Hypothesis~\ref{hyp:grid} use the upper and lower halves
of $I$ ordered by absolute value, as in Lemma~\ref{lem:packing}.
For $|I|$ sufficiently large, take an upper anchor $a$ and
$r-1$ lower indices avoiding the exceptional polynomial. Write
$L=h(T_a/d)\ge\log Y$. We have $w(E)\le(2/\lambda)L$.
The $r$ numerators cost at most
$r(\log C+\gamma L-\tau\log Y)$ outside $E$, and $d$ costs
at most $L$. Each index difference has height at most
$\theta\log Y$. The inequality for $D_r$ now gives
\[
 [r(1-\gamma)-2-2/\lambda-\xi]L
 \le [(1+\xi)(r-1)\theta-r\tau]\log Y+O_{r,\xi,C}(1).
\]
At $\xi=0$ the left coefficient exceeds both zero and the
right coefficient for large $r$, since $\rho>0$. Fix such an $r$
and then a sufficiently small $\xi>0$. This bounds $L$ and hence
$Y$, again bounding the size of the block. In both proofs, undo
the selection and partition the progression into
$O(1+kY^{-\theta})$ blocks.
\end{proof}

\begin{corollary}[Intervals and arbitrary steps]\label{cor:moveS}
Under either input in Theorem~\ref{thm:moveS}, for $0<\gamma<1$,
$0<\rho<1-\gamma$, $C\ge1$ and $\epsilon>0$ we have
\begin{align*}
 \#\{i\in J: X\le T_i\le2X,\ \operatorname{rad}_S(T_i)
                 \le CT_i^\gamma\}
   &\ll_{\gamma,\rho,C,\epsilon} e^{\epsilon s},\\
 \#\{0\le i<k:T_i\ne0,\ \operatorname{rad}_S(T_i)
                 \le C|T_i|^\gamma\}
   &\ll_{\gamma,C,\epsilon} e^{\epsilon s}k^{\gamma+\epsilon}.
\end{align*}
The first estimate concerns integer indices in any real interval
$J$ of length at most $X^{1-\gamma-\rho}$, $X\ge2$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:moveS}]
Reindex the first interval, taking $Y=X$, $\tau=0$ and
$\theta=1-\gamma-\rho$. For the second estimate take $Y=k$,
$\tau=0$ and $\theta$ between $\max(0,1-\gamma-\epsilon)$
and $1-\gamma$. Below $k$ each absolute value occurs at most twice.
The count there is bounded by
\[
 2C k^{\gamma+\epsilon}
 \sum_{v\ge1}\frac{v^{-\epsilon}}{\operatorname{rad}_S(v)}
 =2C k^{\gamma+\epsilon}
 \prod_{p\notin S}\left(1+\frac{1}{p(p^\epsilon-1)}\right)
 \prod_{p\in S}(1-p^{-\epsilon})^{-1}.
\]
The first product is bounded and each sufficiently large prime in
the second contributes at most $e^\epsilon$. This proves the claim.
\end{proof}

\begin{proposition}[Limits of uniformity]\label{prop:Sbound}
For $0<\gamma<1$, $0<\theta<1-\gamma$ and every $\eta>0$,
there are arbitrarily large $s$, sets $S$ of $s$ primes and
intervals in $[X,2X]$ of length at most $X^\theta$ containing at least
\[
                  \exp\!\left(s^{\theta/(1-\gamma)-\eta}\right)
\]
integers $y$ with $\operatorname{rad}_S(y)\le y^\gamma$.
For $1-\gamma<\theta<1$ the count is unbounded even for
$S=\varnothing$. Both assertions are unconditional.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:Sbound}]
Choose $\max(0,\theta/(1-\gamma)-\eta)<b<\theta/(1-\gamma)$
in the first assertion. Set $t=\lfloor s^b\rfloor$,
$P=2s\log s$ and $Z=P^{t/(1-\gamma)}$. By the prime number
theorem we may take $s$ primes from $[P,2P]$ for $S$. Multiply
each product of $t$ distinct primes of $S$ by each positive integer
$v\le Z^\gamma$ coprime to all of $S$. At most
$Z^\gamma s/P$ candidates for $v$ are removed. Distinct choices give
distinct products $y$, and $y\ge Z^{1-\gamma}v$ implies $v\le y^\gamma$.
Thus $\operatorname{rad}_S(y)\le v\le y^\gamma$.
All products are at most $2^tZ=Z^{1+o(1)}$.
Their number is at least
\[
 \tfrac12 Z^\gamma \binom{s}{t}
 \ge \tfrac12 Z^\gamma(s/t)^t
 =Z^{1-b(1-\gamma)+o(1)} .
\]
Partition into dyadic intervals $[X,2X)$ and subdivide each into
at most $1+X^{1-\theta}$ intervals of length at most $X^\theta$.
There are at most $Z^{1-\theta+o(1)}$ pieces in all.
Some piece contains at least $Z^{\theta-b(1-\gamma)+o(1)}$
products, giving the assertion since $\log Z\gg s^b\log s$.

For the second assertion take the least $j$ with
$2^j\ge4X^{1-\gamma}$. The interval $[X,X+X^\theta]$ contains
$\gg X^{\theta+\gamma-1}$ multiples $y$ of $2^j$, and
$\operatorname{rad}(y)\le 2y/2^j\le X^\gamma$.
\end{proof}
These examples rule out polynomial dependence on $s$. They do not
decide the endpoint $\theta=1-\gamma$ or the optimal dependence for
a fixed smaller $\theta$.

\subsection{A uniform remainder and the maximizing step}\label{sec:allsteps}

For squarefull numbers in residue classes see
Chan and Tsang~\cite{CTres} and Munsch~\cite{Mres}. We seek an
error in the number of positions, independent of the magnitudes
of either endpoint. In particular the next estimate is additive.
Its main term may be smaller than the error on a distant interval.

\begin{theorem}[Uniform remainder]\label{thm:Serror}
Fix $m\ge2$. Under either input in Theorem~\ref{thm:moveS},
for every $\epsilon>0$ and all finite sets $S$,
\[
 Q_m(S)=W_d(n/d+k-1)-W_d(n/d)
     +O_{m,\epsilon}\!\left(e^{\epsilon s}k^{1/(m+1)+\epsilon}\right).
\]
The exponent $1/(m+1)$ in this one-term formula cannot be reduced,
even at step one with $S=\varnothing$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:Serror}]
Put $\alpha=1/m$, $\beta=1/(m+1)$ and take
$0<\nu<\min(\epsilon/5,\alpha-\beta,1/10)$.
For $\mathcal B$ as in~\eqref{eq:bsum},
\[
 \sum_{B\in\mathcal B} B^{-\beta-\nu}\ll_{m,\nu}e^{\nu s}.
\]
Indeed, outside $S$ the factors are $1+O_m(p^{-1-(m+1)\nu})$,
and on $S$ each factor is at most $(1-p^{-\beta-\nu})^{-1}$,
which is at most $e^\nu$ for all sufficiently large $p$.
In particular
\[
 \#\{B\le k\}\ll_{m,\nu}e^{\nu s}k^{\beta+\nu},\qquad
 \sum_{B>k} B^{-\alpha}\ll_{m,\nu}e^{\nu s}k^{\beta+\nu-\alpha},
\]
where both ranges are in $\mathcal B$. The root estimate in the
proof of Theorem~\ref{sp:better} gives
$C_d(a)\ll_{m,\nu} e^{\nu s} d^{\alpha-1+\nu}$ for $(a,d)=1$.

For $d>k^3$, at most one term has absolute value below $d/2$.
All other qualifying terms satisfy
$\operatorname{rad}_S(T_i)\le|T_i|^\alpha$. Apply
Theorem~\ref{thm:moveS} with $Y=d/2$, $\gamma=\alpha$, $\tau=0$,
$\theta=2/5$ and loss $\nu$ to count $O_{m,\nu}(e^{\nu s})$
terms. Concavity on each side of zero bounds the main term by
$O_{m,\nu}(e^{\nu s}k^\alpha d^{\alpha-1+\nu})=O_{m,\nu}(e^{\nu s})$.

For $d\le k^3$, first count terms $|T_i|=Bv^m$ with $B\le k$.
For each sign and each $B$ coprime to $d$, intersect the signed
segment with the positive half-line. A nonempty interval with
endpoints $A,H$ for the absolute value contributes
$(H^\alpha-A^\alpha)/(dB^\alpha)+O(1)$ per allowed residue
class of $v$ modulo $d$, also when $A=0$ and zero is excluded.
The total rounding error is
$O_{m,\nu}(d^\nu e^{\nu s}k^{\beta+\nu})$. Extending the main terms
to $B>k$ costs
\[
 \ll_{m,\nu} d^{\nu-1}(kd)^\alpha
              e^{\nu s} k^{\beta+\nu-\alpha}
 \le e^{\nu s} k^{\beta+\nu}
\]
up to a constant. Here we used $H^\alpha-A^\alpha\le(kd)^\alpha$.
The two extended sums give precisely the stated difference of $W_d$.

Finally, when $B>k$ each prime outside $S$ dividing $B$ occurs
there to order at least $m+1$. Thus
\[
 \operatorname{rad}_S(T_i)\le B^\beta v
       =|T_i|^\alpha B^{\beta-\alpha}
       \le |T_i|^\alpha k^{-(\alpha-\beta)}.
\]
Also $|T_i|\ge k$. Apply Theorem~\ref{thm:moveS} with $Y=k$,
$\gamma=\alpha$, $\tau=\alpha-\beta$, $\theta=1-\beta-\nu$
and loss $\nu$. This gives $O_{m,\nu}(e^{\nu s}k^{\beta+\nu})$
terms. Since $d^\nu\le k^{3\nu}$, all errors have the required size.

For sharpness take $1,\dots,k$ and $S=\varnothing$. The count is
$\sum_B\lfloor(k/B)^\alpha\rfloor$ and the main term is
$(k^\alpha-1)\sum_B B^{-\alpha}$. The main term minus the count
is the sum of the fractional parts less the fixed constant
$\sum_B B^{-\alpha}$. For squarefree $b$ in
$(k^\beta,2k^\beta]$, the integer $B=b^{m+1}$ belongs to
$\mathcal B$ and its fractional part is at least $2^{-(m+1)/m}$.
There are $\gg k^\beta$ such $b$. Indeed squares of integers
$j\ge2$ exclude at most
$k^\beta\sum_{j\ge2}j^{-2}+O(k^{\beta/2})$ candidates, and the
sum is less than one. This proves the unconditional lower bound
for the remainder.
\end{proof}

\begin{lemma}[A gap in the leading coefficient]\label{lem:allgap}
Put $C_{m,S}=\sum_{B\in\mathcal B} B^{-1/m}=C_1(1)$.
For each $m\ge2$ there is $c_m>0$ such that
$C_d(a)\le(1-c_m)C_{m,S}$ for every $d>1$, $(a,d)=1$
and every finite set $S$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:allgap}]
Let $\rho_m(q)$ count the $m$th roots of unity modulo $q$ and
$L_p$ denote the local factor of $C_{m,S}$. For $p\notin S$ this
factor equals $L_p^0=1+\sum_{j=1}^{m-1}p^{-1-j/m}$. For $p\in S$
it is $1+\sum_{j=1}^{m-1}p^{-j/m}\ge L_p^0$.
Each nonempty fibre has exactly $\rho_m(d)$ roots. Discarding
the condition that this fibre be nonempty yields
\[
 \frac{C_d(a)}{C_{m,S}}\le
 \prod_{p^e\parallel d}\frac{\rho_m(p^e)}{p^{e(1-1/m)}L_p}.
\]
Suppose first $m\ge3$. At $2^e$ with $e\le m$ the kernel has size
at most $2^{e-1}\le2^{e(1-1/m)}$. For $e>m$ the kernel has size
one for odd $m$. For even $m\ge4$ its size is at most
$2m\le 2^{m-1}<2^{(m+1)(1-1/m)}$, by the structure of the unit group.

For odd $p$ put $q=p^e$ and $h=\rho_m(q)=\gcd(m,\varphi(q))$.
If $h=1$ the factor is less than one. For $h>1$,
$h^{m/(m-1)}\le h^{h/(h-1)}$ and the function
$x^{x/(x-1)}$ increases for $x>1$ by $\log x<x-1$.
When $e\ge2$ we have
\[
 q^{1/\varphi(q)}\le p^{2/(p(p-1))}<p/(p-1).
\]
The first inequality follows from $e\le2p^{e-2}$. For $p=3$
the second reads $3^{1/3}<3/2$. For $p\ge5$ use
$2\log p<p-1$ and $-\log(1-1/p)>1/p$. Hence
$q^{1-1/\varphi(q)}>\varphi(q)$, proving
$h^{m/(m-1)}<q$. For $e=1$ and $h<p-1$ use
$h^{h/(h-1)}\le2h\le p-1$ since $h\le2^{h-1}$.

It remains to treat $h=p-1$, $e=1$. For $p=3$ use $2<3^{2/3}$.
For $p\ge5$ we have $m\ge p-1$ and $L_p^0$ increases with $m$.
It suffices to prove at $x=p^{1/(p-1)}$ that
\[
              (1-1/p)x < 1+\frac{p-x}{p^2(x-1)}.
\]
The right side is $L_p^0$ at $m=p-1$ by geometric summation.
For $p=5,7$ the inequality holds even on replacing $x$
by $3/2,7/5$, respectively, both strict upper bounds.
For $p\ge11$ we have $\sqrt p(x-1)<1$. Indeed, for real $p\ge11$
the logarithmic derivative of $\sqrt p(x-1)$ with respect to
$\log p$ is at most $1/2+1/\log p-p/(p-1)<0$,
by $1-e^{-u}\le u$ at $u=(\log p)/(p-1)$.
At $11$ use $11^{1/10}<13/10$ and $11(3/10)^2<1$.
Consequently $p(x-1)^2<1<x^2-x+1-x/p$,
where the last inequality uses $x-1\ge(\log p)/(p-1)>1/p$.
Rearranging proves the desired local bound.
All local factors are now strictly below one, uniformly for fixed
$m$ since $\rho_m(q)\le2m$ and $L_p\ge L_p^0$.

For $m=2$ the bounds in Corollary~\ref{cor:extstep} using $L_p^0$
leave only $d=8,24$. To obtain a proportional loss for arbitrary
$S$, choose $\ell=3$ at $d=8$ and $\ell=5$ at $d=24$.
Pair each $B$ prime to $d\ell$ with $B\ell^j$, where $j=1$ for
$\ell\in S$ and $j=3$ otherwise. These pairs partition the $B$
prime to $d$. At most one member is congruent to $a$ modulo eight,
a necessary condition for a root. The weight lost is therefore
at least a fraction $1/(1+5^{3/2})$ of the total weight prime to
$d$. Since $1.046(1-1/(1+5^{3/2}))<1$, the gap is uniform here too.
\end{proof}

\begin{theorem}[Maximizing primitive progressions]\label{thm:allstep}
Assume either input of Theorem~\ref{thm:moveS}. Fix $m\ge2$,
$A>0$ and $\epsilon>0$. For $s\le A\log k$ the maximum of $Q_m(S)$
over primitive progressions of length $k$ equals
\[
  C_{m,S}k^{1/m}
   \begin{cases}
    1 &\text{for positive terms},\\
    2^{1-1/m} &\text{when signs are allowed}
   \end{cases}
    +O_{m,A,\epsilon}(k^{1/(m+1)+\epsilon}).
\]
Every maximizer has step one for sufficiently large $k$ depending
only on $m,A$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:allstep}]
Use Theorem~\ref{thm:Serror} with loss $\epsilon/(1+A)$.
For $\alpha=1/m$, concavity bounds the change in $t^\alpha$
on a nonnegative interval of length $k-1$ by $(k-1)^\alpha$.
For a segment crossing zero the sum of the two powers is at most
$2^{1-\alpha}(k-1)^\alpha$. Lemma~\ref{lem:allgap} therefore saves
a fixed proportion of either displayed leading term at every
$d>1$. At step one the segment starting at one or the segment
centered within $1/2$ of zero gives the corresponding leading
term with endpoint error $O(C_{m,S})$. The Euler product bound
in Theorem~\ref{thm:Serror} gives $1\le C_{m,S}\ll_{m,A,\epsilon}
k^\epsilon$. Taking $\epsilon<\alpha-1/(m+1)$ makes the errors
smaller than the gap. A bound with larger $\epsilon$ follows as well.
\end{proof}

In particular the positive step-one case with $S=\varnothing$
implies the short-interval conjecture of Chan~\cite[Conjecture~1]{ChanI}
under either product hypothesis. Indeed $(x,x+y]$ with $y\ge1$
contains at most $\lceil y\rceil$ consecutive integers, and the
finitely many short lengths can be absorbed into the constant.

\section{A squarefree coefficient in the quartic problem of Luca}
\label{sec:luca-near}
The exceptional index in Article IV leads to a simultaneous
prime-value problem. Here we keep the base $q$ prime and prescribe
the entire power $y^m$. The coefficient can have
several prime factors. The result is independent of the spectral
comparison and of Schinzel's hypothesis. Write $\Omega$ for the number
of prime factors counted with multiplicity and $P^-$ for the least
prime factor.

\begin{theorem}\label{thm:luca10}
Let $X$ be sufficiently large. Uniformly for positive integers $m\ge3$
and $y$ satisfying $16\mid y^m$ and $y^m\le8X$, there are
$\gg X/(\log X)^3$ primes $X<q\le 2X$ with
\[
 x^4-q^4=P y^m,\qquad x=q+y^m/4,\qquad q\nmid x,
 \qquad \gcd(P,qy)=1,
\]
where $P$ is squarefree, $2\le\Omega(P)\le10$ and
$P^-(P)\ge X^{1/15}$. Alternatively one can require
$P^-(P)\ge X^{0.116}$ and $\Omega(P)\le25$ with the same order of
lower bound.
\end{theorem}

For fixed $m\ge3$, summing over multiples of four in the
allowed range gives $\gg_m X^{1+1/m}/(\log X)^3$ distinct tuples.
In particular $y$ can grow on the scale $X^{1/m}$. The two nonconstant
factors in the proof prevent this construction from giving $P$ prime.

\begin{proof}[Proof of Theorem~\ref{thm:luca10}]
Put $c=y^m/8$, so $c$ is even and $1\le c\le X$. Then
\[
 (q+2c)^4-q^4=8c H_c(q),\qquad
 H_c(T)=(T+c)((T+c)^2+c^2).
\]
The two factors are odd, greater than one and coprime since $q>c$.
Also $H_c(q)$ is coprime to $2cq$. Indeed at a prime dividing
$c$ its reduction is $q^3$, and modulo $q$ it is $2c^3$. The
integer $q$ cannot divide $x$ since $q>c$ is odd. Every prime of
$y$ divides $2c$. These observations verify the two coprimality
requirements independently of the sieve.

\smallskip
\noindent\emph{Uniform distribution.}
For a prime $p$ the number of invertible roots modulo $p$ of $H_c$ is
\[
 \rho_c(p)=
 \begin{cases}
 0 & p\mid 2c,\\
 2+\chi_{-4}(p)& p\nmid 2c,
 \end{cases}
\]
where $\chi_{-4}$ is the nonprincipal character modulo four.
The linear factor gives one root, and the quadratic gives
$1+\chi_{-4}(p)$ roots if $p\nmid 2c$. They are distinct and nonzero
because $c$ is invertible and $p$ is odd.
In particular $g(p)=\rho_c(p)/(p-1)<1$. Extend $g$ multiplicatively
to squarefree integers and set $V(z)=\prod_{p<z}(1-g(p))$.
The prime number theorem in the two reduced classes modulo four
gives the dimension-two upper bound
\[
 \frac{V(w)}{V(z)}\le
 \left(\frac{\log z}{\log w}\right)^2
 \left(1+O(1/\log w)\right),\qquad
 V(z)\gg(\log z)^{-2}\quad(2\le w\le z).
\]
Indeed deleting the primes of $c$ decreases the ratio and increases
the product.

Let $N=\pi(2X)-\pi(X)$, let $\mathcal A$ consist of $H_c(q)$ at
these primes, and write $R_d=\#\mathcal A_d-Ng(d)$, where a subscript
denotes divisibility. For any fixed $A,B>0$ there is a constant $C$
such that for $D=X^{1/2}(\log X)^{-C}$,
\[
 \sum_{d\le D}\mu^2(d)B^{\omega(d)}|R_d|\ll_{A,B} X(\log X)^{-A}.
\]
In fact $|R_d|\le3^{\omega(d)}E_d$ for squarefree $d$, with $E_d$
the largest discrepancy from $N/\varphi(d)$ in a reduced residue class.
Bombieri--Vinogradov~\cite[Ch.~17]{IK} controls $\sum E_d$ with any logarithmic saving.
The elementary bound $E_d\ll X/\varphi(d)$ and the Euler product give
\[
 \sum_{d\le D}\frac{\mu^2(d)(3B)^{2\omega(d)}}{\varphi(d)}
 \le\prod_{p\le D}\left(1+\frac{9B^2}{p-1}\right)
 \ll_B(\log X)^{9B^2}.
\]
To use this estimate, square the weighted sum after applying
Cauchy--Schwarz with the factors
$E_d^{1/2}$ and $(3B)^{\omega(d)}E_d^{1/2}$. The two resulting
sums are $\ll X/(\log X)^{2A+9B^2}$ and
$\ll X(\log X)^{9B^2}$ after increasing $C$. No constant in this
argument depends on the factorization of $c$.

\smallskip
\noindent\emph{Removing squares.}
For either $z$ in the theorem, among the sifted values with no prime
factor below $z$, the number divisible by a square greater than one is
$o(X/\log^3 X)$. For $z\le p\le X^{3/4}$ there are at most three
root classes modulo $p^2$ by simple lifting, since primes dividing
$2c$ do not occur. Summing costs $O(X/z+X^{3/4})$.
For larger $p$, only the quadratic factor can be divisible by $p^2$,
and with $u=q+c$ we have
\[
 u^2-kp^2=-c^2,\qquad 1\le k\le10X^{1/2}.
\]
For square $k$ the factorization gives $O(\tau(c^2))$ possibilities
per $k$, where $\tau$ counts positive divisors. Otherwise, in the
maximal order of $\mathbb Q(\sqrt k)$ the principal ideal generated by
$u+p\sqrt k$ has norm $c^2$. At most $\tau(c^2)$ ideals have this
norm by prime splitting. For each such ideal the positive generators
in the chosen embedding lying between $1$ and $7X$ number
$O(\log X)$, since ratios are units and every real quadratic unit
greater than one is at least $(1+\sqrt5)/2$. Here $u\le3X$ and $p\sqrt k=\sqrt{u^2+c^2}\le\sqrt{10}X$,
which justifies the upper bound $7X$. Each generator determines $u,p$
for fixed nonsquare $k$. Summing over $k$ and using the divisor bound
gives $O_\epsilon(X^{1/2+\epsilon})$ uniformly in $c$.

\smallskip
\noindent\emph{Sieve and weights.}
Use the dimension-two Diamond--Halberstam--Richert sieve with lower
and upper functions $f_2,F_2$ in the normalization of Franze and Kao~\cite[(19)--(25)]{FK} and
Booker and Browning~\cite[\S3]{BB}. We use
$4.25<\beta_2<4.27$ from Franze~\cite[Table~1]{Fr}.
For $z=X^{0.116}$ the limiting sieve parameter
$0.5/0.116>4.27$ gives $\gg NV(z)$ survivors, and
$H_c(q)\le30X^3<z^{26}$ for sufficiently large $X$. Removing squares
gives the alternative assertion.

For the first assertion take $z=X^{1/15}$, $b=0.42$, $Y=X^b$.
Give the sifted values $n$ weight
\[
 3.85-\sum_{z\le p<Y,\ p\mid n}\left(1-\frac{\log p}{\log Y}\right).
\]
The lower sieve at level $D$ for the first term and the upper sieve at
level $D/p$ on $\mathcal A_p$ give total weight at least
\[
 NV(z)\left(3.85f_2(7.5)-I+o(1)\right),\qquad
 I=2\int_{1/15}^{b}(1-t/b)F_2(7.5-15t)\frac{dt}{t}.
\]
Indeed the upper sieve argument stays above $1$ and its remainder
sum involves $R_{pd}$ with $d$ supported below $z$ and $pd\le D$.
The weighted discrepancy estimate applies, and each product has
only one prime at least $z$. For the main term, bounding
$g(p)$ by $(2+\chi_{-4}(p))/(p-1)$ and partial summation give the
integral uniformly in $c$. All fixed sieve arguments change by
$o(1)$ on using the logarithmic factor in $D$.

For clarity we give the numerical inequalities with reproducible
rational bounds. Write $A_2=8e^{2\gamma}\in(25.3,25.4)$ and
\[
 B(u)=1-2\int_2^{\max(2,u)}(w-2)^2 w^{-3}\,dw.
\]
Up to $4.25<\beta_2<\alpha_2$, $F_2=1/\sigma_2$, where
$\sigma_2(u)=u^2/A_2$ up to two and
$(\sigma_2(u)/u^2)'=-2\sigma_2(u-2)/u^3$ thereafter.
Thus $u^2 B(u)/A_2\le\sigma_2(u)\le u^2/A_2$, with equality
on the left through four. For $v>2$ the integral in $B$ before multiplication by two is
$\log(v/2)+4/v-2/v^2-3/2$. The interval for $A_2$ follows, for
example, by bounding Euler's constant between
$\sum_{j=1}^{10000}1/j-\log10001$ and
$\sum_{j=1}^{10000}1/j-\log10000$.

\smallskip
\noindent\emph{Extending the upper estimate across the sieve transition.}
An upper bound by $F_2(4.25)$ throughout the upper part of the
integral sacrifices a factor in the almost-prime result. We give a
bound which is valid without the numerical value of $\alpha_2$.
Set $C(v)=v^2F_2(v)$, so that $C(v)=v^2/\sigma_2(v)$ up to
$\alpha_2$ and $C'(v)=2v f_2(v-1)$ above $\alpha_2$.
For $v\le 5.25$,
\[
 C(v)\le25.4/B(v).
\]
Indeed this follows from the bound on $\sigma_2$ before the
transition. In the part of this interval after the transition,
$C$ is constant because $v-1\le4.25<\beta_2$, while $B$ is
nonincreasing. Next, for $5.25\le v\le6.5$,
\[
 C(v)-v^2<9.27 .
\]
On the portion before the transition this follows from
$25.4/B(v)-v^2<9.27$. To check that inequality, take the
$1250$ subintervals $[l,r]$ of length $.001$ and use
$25.4/B(r)-l^2$ on each. After the transition the derivative of
$C(v)-v^2$ is $2v(f_2(v-1)-1)\le0$, which proves the claim by
continuity. The argument of $F_2$ in $I$ belongs to $[1.2,6.5]$.

Integrate by upper rectangles on $2000$ equal intervals of $t$,
taking $(1-t/b)/t$ at the left endpoint and using the bound for
$F_2$ at the right endpoint. This is valid by monotonicity of $F_2$
as a function of $v$. We obtain $I<3.19$.
For the lower bound use $(u^2 f_2(u))'=2u F_2(u-1)$ above $\beta_2$.
Since $F_2\ge1$,
\[
 f_2(7.5)\ge1-(4.27/7.5)^2+
 \frac{2}{7.5^2}\int_{4.27}^{5.25}u\big(F_2(u-1)-1\big)\,du>.832 .
\]
On subintervals of width $.01$ use the left value of $u$ and
lower-bound $F_2(v)$ at the right value of $v=u-1$ by
$25.3/(v^2 B(v))$ up to four and $25.3/v^2$ thereafter.
All the lower bounds used for $F_2(v)-1$ here are nonnegative.
For $v>2$, put $w=(v-2)/(v+2)$. Truncating the positive series
for $\log(v/2)=2\operatorname{arctanh}(w)$ after degree fifteen
has error at most $2w^{17}/(17(1-w^2))$. Rounding each upper
rectangle upward to a multiple of $10^{-8}$ still gives the
strict inequality for $I$.

Since $3.85(.832)>3.19$ and each weight is at most $3.85$,
discarding nonsquarefree values leaves $\gg NV(z)$ values of
positive weight. For each such $n$ the sum defining the penalty is
at least $\Omega(n)-\log n/\log Y$, since all primes of $n$ exceed
or equal $z$, and terms with $p\ge Y$ would be nonpositive. Hence
\[
 \Omega(n)<3.85+\log n/\log Y
 \le3.85+3/.42+o(1)=1539/140+o(1)<11 .
\]
Integrality yields the bound of ten claimed in the first assertion.
\end{proof}

\section{A conductor bound for mixed prime multiplicities}\label{sec:cond}
Let $x,y$ be relatively prime nonzero integers, $N=x^2+y^3$, $|N|>1$.
Put
\[
 R(N)=\prod_{\substack{q\mid N\\q\ge5}}q,\qquad
 m(N)=\min_{q\mid N}v_q(N).
\]
All products and minima here run over primes. Call $N$ $k$-full if $m(N)\ge k$.
We take as input Cremona's enumeration of the rational elliptic curves
of conductor strictly below $500\,000$ \cite{Cr}. The calculation uses all its rows.
The global assertion below requires completeness of the external
enumeration and fidelity of the supplied extract to those rows.
The inverse map from a row to a primitive pair is proved here.

\begin{theorem}\label{thm:eight}
Given this enumeration, if $m(N)\ge7$ and $R(N)\le578$, the table is exact.
\begin{center}
\begin{tabular}{rrlr}
\toprule
$|x|$ & $y$ & $N$ & rows giving this pair\\\midrule
13&7&$2^9$&8\\
71&$-17$&$2^7$&8\\
$1\,549\,034$&$-15\,613$&$-33^8$&16\\
$2\,213\,459$&$1\,414$&$65^7$&8\\
$9\,101\,359$&$-43\,873$&$-2^7 3^7 7^8$&16\\
$15\,312\,283$&$9\,262$&$113^7$&8\\
$21\,063\,928$&$-76\,271$&$17^7$&8\\
$30\,042\,907$&$-96\,222$&$43^8$&8\\
\bottomrule
\end{tabular}
\end{center}
In particular $m(N)\le9$ when $R(N)\le578$, and equality occurs only at
$(|x|,y)=(13,7)$. No bound on the height of $x$ or $y$ is imposed.
\end{theorem}

\subsection{Minimizing at two and three}
For the Frey curve $F:V^2=U^3+3yU-2x$ the invariants are
$c_4=-144y$, $\Delta=-1728N$ and $j=1728y^3/N$.
We give the local argument because $N$ need not be a perfect power.
Compare the tables in \cite{FNS}.

\begin{lemma}\label{lem:twist}
For $m(N)\ge7$ a quadratic twist by a signed divisor of $6$ has
conductor $C=2^a3^bR(N)$ with the following simultaneous bounds.
\[
\begin{array}{c|ccc}
 &2\mid N&2\nmid N,\ 4\mid y&2\nmid N,\ 4\nmid y\\ \hline
 a\ \text{at most}&1&0&5
\end{array}
\qquad b\le\begin{cases}1&3\mid N,\\3&3\nmid N.\end{cases}
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:twist}]
Away from $2,3$ a prime dividing $N$ is multiplicative by the unit $c_4$
criterion. The other primes there are good, and our twists are unramified.
At $q=2,3$ dividing $N$ we have
$v_q(j)=v_q(1728)-v_q(N)<0$. Thus a local quadratic twist is multiplicative.
Only the twisting character on inertia matters for the conductor.
The four classes at $2$ modulo unramified characters are represented by
$1,-1,2,-2$ since the unramified quadratic class is $5$.
At $3$ the two classes are represented by $1,3$.
Consequently we can first choose the power of $3$ and then use $-1,2$ to
make any required adjustment at $2$. If $3\nmid N$, the original model has
discriminant valuation three there, so Ogg's formula gives $b\le3$.
We use Tate's algorithm and Ogg's formula as in \cite{Sil}.

It remains to give the local choice when $N$ is odd. If $4\mid y$, take a
twist by $\pm2$ with $x'=\pm x\equiv-1\bmod4$, so the coefficients
of the short equation are $12y,-16x'$. Substitution $U=4u$, $V=8v+4$
gives $v^2+v=u^3+(3y/4)u-(x'+1)/4$, of unit discriminant at two.

Suppose $y$ is odd. Then $x$ is even. If $y\equiv1\bmod4$, translate
$U$ by one on the original equation. The constant is divisible by four,
and the linear coefficient is even. The singular point is now at the
origin. Type II is excluded, so there are at least two components.
As $v_2(\Delta)=6$, this gives $a\le5$.

For $y\equiv-1\bmod4$ or $y\equiv2\bmod4$ take the twist by $2$,
with coefficients $12y,-16x$ and discriminant valuation twelve.
At the cubic step of Tate's algorithm the polynomial is
$T^3+3yT-2x$ modulo two. In the first case its double root is $1$.
After translation by $2$ the coefficients $a_2,a_4,a_6$ are
$6,12(1+y),8(1+3y-2x)$. Their valuations are $1,\ge4,\ge4$.
Translate $V$ by $4h$ with $h\in\{0,1\}$ chosen to raise
$v_2(a_6)$ to at least five. Then $8\mid a_3$, $16\mid a_4$.
The first two double-root tests have repeated roots, since their linear
coefficients reduce to $a_3/4$ and $a_4/8$ respectively. Thus the type
is $I_\nu^*$ with $\nu\ge3$ if minimal.
In the second case the cubic has a triple root at zero. As $x$ is odd,
translation of $V$ by $4$ gives $8\mid a_3$, $8\mid a_4$, $32\mid a_6$,
so the test for $\mathrm{IV}^*$ has a repeated root. The possible minimal
types are $\mathrm{III}^*$ and $\mathrm{II}^*$. In both cases we have at
least eight components if minimal, hence $a\le12+1-8=5$. If nonminimal,
the minimal discriminant is already a unit.
\end{proof}

\subsection{Recovering the primitive pair from a database row}
\begin{proof}[Proof of Theorem~\ref{thm:eight}]
In fact the table holds whenever the bound on $C$ in Lemma~\ref{lem:twist}
is below $500\,000$. In particular $864\cdot578=499\,392$ suffices.
For a minimal model in the table of curves set $u=c_4$, $v=c_6$,
$D=u^3-v^2=1728\Delta$ and $g=\gcd(u^3,v^2)>0$.
We can discard $uv=0$. By the invariance of $j$ under twisting,
\[
 \frac{u^3}{D}=\frac{y^3}{N},\qquad
 \frac{-v^2}{D}=\frac{x^2}{N}.
\]
After division by $g$, the numerators $u^3/g$ and $-v^2/g$
are relatively prime. Their sum is $D/g$ and on the other side the
numerators $y^3$ and $x^2$ are relatively prime as well. The only
ambiguity is simultaneous negation of both numerators and their
denominator. Since $-v^2/g<0$ and $x^2>0$, the signs are opposite.
Thus $N=-D/g$, $x^2=v^2/g$ and $y^3=-u^3/g$.
In particular $g$ must be both a cube and a square, hence $g=t^6$
with $t$ a positive integer. Conversely such a row recovers
$(|x|,y)=(|v|/t^3,-u/t^2)$, integral and primitive by the definition
of $g$. We check the sum and factor $|N|$ exactly.

For the necessary preliminary test let $C'$ be the conductor of the row
with all factors $2,3$ removed. For the twist we seek, $C'=R(N)$,
so $(C')^7\mid D$. This is the only sieve used before reconstruction.
The counts on the fifty consecutive files of width $10\,000$ are
\[
\begin{array}{lr}
\text{All curves}&3\,064\,705\\
uv\ne0,\ (C')^7\mid D&1\,648\\
\text{Also } |D|>g &1\,536\\
\text{Also }g=t^6&696\\
\text{Also }m(-D/g)\ge7&80\\
\text{Distinct }(|x|,y)&8
\end{array}
\]
The histogram at the fourth line for minimum orders $1,\dots,9$ is
$(248,126,52,96,94,0,48,24,8)$. The last eighty rows give precisely the
pairs displayed, each of which satisfies the required conditions.
The extract records the input file identifiers, raw selected rows and
integer invariants. The supplied verifier can also repeat the full scan.
\end{proof}

\begin{corollary}\label{cor:cutoffs}
For $m(N)\ge10$ the following strict lower bounds hold, given the same enumeration.
\[
\begin{array}{c|rrrrr}
 \text{condition}&\text{all}& 2\mid N&3\mid N&6\mid N&4\mid y\\\hline
 R(N)>&578&9259&5208&83333&18518
\end{array}
\]
For $N=z^n$, $n\ge10$, in particular $|z|\ge579$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:cutoffs}]
The respective multipliers of $R(N)$ in Lemma~\ref{lem:twist} are at most
$864,54,96,6,27$. The scan shows that none can give a conductor below
$500\,000$. The last assertion follows from $R(N)\mid z$.
\end{proof}

\subsection{A bound independent of the support under the height comparison}
Put $M_0=\max(x^2,|y|^3,|N|)$, $H=\log M_0$, $L=\log|N|$.
The spectral input used here is exactly the following specialization of
Paper VI~\cite{VI}, including its local bounds. We specify the inequalities
to separate them from the rest of the argument. In the case $m(N)\ge18$
we assume
\begin{equation}\label{eq:initial}
 H<143,\qquad \alpha L<H+3.32469,\qquad \alpha=1.072991.
\end{equation}
When $(N,6)=1$ and $4\nmid y$, put $b=N/M_0$, $c=x^2/M_0$,
$G(T)=27T^2-18T-1$. Let $t_i$ be the four roots of $bG(T)^2-64cT$
and define
\[
 \mathcal A=\frac{\log(729|b|)+3\sum_{i=1}^4\log(1+|t_i|^{1/3})}{24}.
\]
In that case we use the more precise version of the second estimate
\begin{equation}\label{eq:precise}
 \kappa\log |y|^3<
 H/24+\mathcal A-.31891+.192\log 2+
 (1/4+7/18)\log 3,\qquad \kappa=.050045 .
\end{equation}
The first estimate uses the degree-six comparison
and the main height theorem of VI, with minimum order $18$.
For the second estimate, retain the term $\mathcal A$ before
the rounding to $.571$ in the fibre average of the degree-$24$
cover in VI. For $v_2(y^3)=0,3$ the loss at two is at most $1/6$
and $1/24+3\kappa<.192$, respectively. The bound at three
is $7/18$ because $3\nmid N$. The correction from primes
$p>3$ dividing $N$ is bounded by
$\frac38\sum_{p>3,\ p\mid N}\max(0,1-v_p(N)/18)\log p=0$.
Inserting these estimates in the averaged second comparison of VI
gives \eqref{eq:precise}. Both marked profiles from VI are inputs. The bare assertion of Beal's
conjecture does not supply these estimates.

\begin{theorem}\label{thm:17}
Under \eqref{eq:initial}, \eqref{eq:precise} in their respective ranges,
and the enumeration above, every primitive pair with $xy\ne0$, $|N|>1$
has a prime $q$ such that $1\le v_q(N)\le17$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:17}]
Suppose $m(N)\ge18$. From \eqref{eq:initial},
\[
  R(N)\le e^{L/18}<\exp\big((143+3.32469)/(18\alpha)\big)<1952.
\]
Corollary~\ref{cor:cutoffs} forces $(N,6)=1$ and $4\nmid y$.
For $H<119$ the same inequality with $119$ in place of $143$ gives
$R(N)<564$, impossible. Thus $H\ge119$ and
\[
 |b|=e^{L-H}<\exp((119+3.32469)/\alpha-119)<.007.
\]
Since the two large terms have opposite signs, $c$ and $|y|^3/M_0$
are at least $.993$.

On both circles $|T|=\rho$, for $\rho=.00012$ and $1.7$,
\[
 .007(27\rho^2+18\rho+1)^2<64\cdot.993\rho.
\]
Rouch\'e's theorem gives one root inside the smaller circle and the
other three outside the larger. The Euclidean norm of the coefficient
vector is at most
\[
 \sqrt{.007^2(729^2+972^2+270^2+1)+(64+36\cdot.007)^2}<66.
\]
Jensen's formula and Cauchy--Schwarz give the Mahler measure bound
\[729|b|\prod_i\max(1,|t_i|)<66.\]
Since $.05^3>.00012$ and
$.84^3>1/1.7$, factoring out the large roots gives
\[
 \mathcal A < (\log66+3\log1.05+9\log1.84)/24<.410.
\]
Substitute this estimate and $\log|y|^3\ge H+\log .993$ in
\eqref{eq:precise}. The result is
\[
 (\kappa-1/24)H
 < .410-.31891+.192\log2+(1/4+7/18)\log3-\kappa\log .993
 <111(\kappa-1/24),
\]
contradicting $H\ge119$. All decimal inequalities here can be checked
by the series for $\log x$ in $(x-1)/(x+1)$ with a geometric tail.
\end{proof}

The conclusion applies even when no integer greater than one divides all
positive valuations. The fifth row of Theorem~\ref{thm:eight} gives such a
mixed example. The local bound $9$ is sharp, whereas the global bound
$17$ leaves open the possibility of minimum orders from $10$ to $17$.
It directly excludes all nonunit perfect powers of exponent at least $18$
under the indicated assumptions, without the modular sieve in VI.

\section{One comparison curve for all prime divisors above seven}
\label{sec:freylevel}

Suppose that
\[
 x^2+y^3=z^n,\qquad xyz\ne0,\qquad (x,y)=1,\qquad |z|>1.
\]
We write
\[
 M=\prod_{\substack{p\mid n\\p\ge11}}p,\qquad M_*=\prod_{\substack{p\mid n\\p\ge11}}p^{v_p(n)},\qquad
 R=\prod_{\substack{q\mid z\\q\ge5}}q.
\]
Attach the Frey curve
\[
 F:\ V^2=U^3+3yU-2x .
\]
The products are over primes. Let $\mathcal E$ consist of all twists by
$d\in\{\pm1,\pm2,\pm3,\pm6\}$ of the seven elliptic curves in
Table~\ref{tab:freylevel}. We count these curves up to rational isogeny.
All their bad primes belong to $\{2,3\}$.

\begin{theorem}\label{thm:freylevel}
If $M>1$, there is a unique rational isogeny class in $\mathcal E$ with
a representative $E$ satisfying
\[
                     F[M]\simeq E[M]
\]
as Galois modules over $\mathbb Q$. For every prime $q\ge5$,
\[
 a_q(E)\equiv
 \begin{cases}
   a_q(F) & q\nmid z,\\
   \delta_q(q+1)& q\mid z
 \end{cases}
 \pmod M ,
\]
where $\delta_q=1$ for split multiplicative reduction of $F$ and $-1$
for nonsplit multiplicative reduction. In particular,
\[
 q\mid z,\ q\ge5\ \Longrightarrow\ q\ge(\sqrt M-1)^2,\qquad
 M\text{ composite}\ \Longrightarrow\ (M,z)=1 .
\]
The same isogeny class works for all prime divisors of $M$.
\end{theorem}

The prime-level input is the conclusion of Freitas, Naskr\k{e}cki and
Stoll~\cite[Lemma~2.3 and Proposition~2.4]{FNS}. We use their
seven-curve assignment as stated. A proof of that assignment is
outside this argument. In particular, we do not rely separately on
the description of the linear inertia group in the proof of their
lemma. No spectral comparison or Frey--Mazur bound enters the theorem.

\begin{proposition}[Prime-power extension with an explicit input]
\label{prop:freypower}
For each $p^r\Vert M_*$ with $r>1$, let $G=F^{(d)}$ be a twist
of conductor $N_0R$ as in the proof below. Assume the following
condition for some such twist at each of these primes.
\begin{quote}
\textbf{(U)} Among normalized newform classes $f$ of weight two,
level $N_0$ and trivial character, with coefficient primes $\lambda$
above $p$, exactly one pair $(f,\lambda)$ satisfies
$\bar\rho_{f,\lambda}\simeq G[p]$ after extending scalars.
This pair has rational coefficients and its elliptic curve is
isogenous over $\mathbb Q$ to a member of $\mathcal E$.
\end{quote}
Then Theorem~\ref{thm:freylevel} holds with $M_*$ in place of $M$.
\end{proposition}

The prime-power assertion uses Dahmen and Yazdani~\cite[Theorem~2
in the arXiv version]{DY}. Condition (U) concerns all newform classes
at the exact level. The existence of a seven-curve comparison
at a single prime does not by itself prove (U).

\subsection{A trace comparison at the residue characteristic}

\begin{lemma}\label{lem:diagonal-level}
Let $p\ge11$, $r\ge1$, and suppose that $F[p^r]\simeq E[p^r]$ with
$E\in\mathcal E$. The two trace congruences of
Theorem~\ref{thm:freylevel} hold modulo $p^r$, including at $q=p$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:diagonal-level}]
The displayed model of $F$ has $c_4=-144y$ and $\Delta=-1728z^n$.
At $q\ge5$ dividing $z$ the invariant $c_4$ is a unit, so this is
a minimal equation with multiplicative reduction. At the other primes
$q\ge5$ the reduction is good. When $q\ne p$, good reduction gives
the comparison by Frobenius. At multiplicative reduction the two
characters of the Tate sequence give the trace $\delta_q(q+1)$
on a lift of arithmetic Frobenius.

At $q=p$, a good supersingular curve has no nonzero unramified
quotient on its residual representation. Indeed its inertia characters
over $\overline{\mathbb F}_p$ are the two fundamental characters of
level two. For a good ordinary curve the connected--\'etale sequence
has an unramified quotient of rank one. Frobenius acts on it by the unit
root $\alpha$ of $X^2-a_pX+p$. For a multiplicative curve the Tate
sequence gives the unramified quotient with Frobenius $\delta_p$.
In both latter cases the kernel has inertia character the cyclotomic
character. Some inertia element acts there by a scalar whose difference
from $1$ is a unit modulo $p$, so the quotient is the full inertia
coinvariant module even modulo $p^r$.

Thus in the supersingular case both curves have trace zero by Hasse's
bound and divisibility by $p$. Otherwise the isomorphism identifies the
unit roots modulo $p^r$ in the ordinary case, and identifies $\alpha_E$
with $\delta_p$ modulo $p^r$ in the multiplicative case. Substitution
in $a_p(E)=\alpha_E+p/\alpha_E$ gives both assertions.
\end{proof}

\subsection{Separation of the twists}

\begin{table}[htbp]
\centering
\caption{Trace vectors of the seven untwisted references.}
\label{tab:freylevel}
\begin{tabular}{lrrrrrr}
\toprule
Cremona label & $5$ & $7$ & $11$ & $13$ & $17$ & $19$\\
\midrule
$27\mathrm{a}1$  & 0 & $-1$& 0 & 5 & 0 & $-7$\\
$54\mathrm{a}1$  & 3 & $-1$& $-3$& $-4$ & 0 & 2\\
$96\mathrm{a}1$  & 2 & $-4$& 4 & $-2$& $-6$& $-4$\\
$288\mathrm{a}1$ & $-4$&0&0& $-6$& $-8$&0\\
$864\mathrm{a}1$ & $-1$&$-3$&3&0&4&$-6$\\
$864\mathrm{b}1$ & 2&$-3$&$-6$&$-3$&$-2$&3\\
$864\mathrm{c}1$ & $-2$&1&$-2$&1&$-6$&$-5$\\
\bottomrule
\end{tabular}
\end{table}

Write $Q=(5,7,11,13,17,19)$. Multiply
each entry of the table by the Legendre symbol $(d/q)$ for the
corresponding column $q$. Denote by $\mathcal V$ the set of resulting
distinct vectors. We record the finite arithmetic in enough detail to
repeat it with just the table.

\begin{lemma}\label{lem:separatetwists}
The set $\mathcal V$ has cardinality $48$ and indexes the rational
isogeny classes of $\mathcal E$. For any prime $p\ge11$, reduction
modulo $p$ after omitting the column $q=p$ is injective on $\mathcal V$.
If $F[p]$ and $F[r]$ agree with references in $\mathcal E$ at distinct
primes $p,r\ge11$, these references have the same vector.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:separatetwists}]
The table follows by counting affine points in the integral equations
of~\cite[Lemma~2.3]{FNS} and subtracting that count from $q$. Among the
$56$ twists the coincidences are the pairs differing by $-3$ in the
first row and by $-1$ in the fourth row, in square classes. For the
first row, completing the square gives $V^2=U^3-27/4$, and the
degree-three quotient by the subgroup with nonzero points at $U=0$
takes the constant coefficient $b$ to $-27b$. This gives precisely
the twist by $-3$. In the fourth row the $-1$ twist leaves the short
equation unchanged. Distinct vectors preclude rational isogeny.

We give a short proof using four columns. For
$d=(-1)^a2^b3^c$ in the square-class group write $e_q$ for
the exponent of $-1$ in $(d/q)$. Euler's criterion gives
\[
\begin{array}{c|ccccc}
 q&5&7&13&17&19\\\hline
 e_q& b+c&a+c&b&c&a+b+c
\end{array}
\quad\text{in }\mathbb F_2 .
\]
For instance $2$ and $3$ are both nonsquares modulo $5$,
and only $2$ of the three generators is a nonsquare modulo $13$.
The absolute values in the first two columns are
\[
       (0,1),(3,1),(2,4),(4,0),(1,3),(2,3),(2,1).
\]
They distinguish all seven rows. The entries themselves have absolute
value at most four, so reduction modulo any $p\ge11$ retains them.
Within a row a nonzero entry still distinguishes the two signs
modulo $p$, since twice its absolute value has no prime divisor
above seven.

In rows two, three and five through seven the first two signs
leave only the simultaneous change of $a,b,c$ undetected.
A nonzero entry at any of $13,17,19$ distinguishes this change.
Each such row has at least two of these entries nonzero.
In row one $e_7$ together with $e_{13}$ or $e_{19}$ determines
the class modulo $-3$. In row four $e_5$ together with $e_{13}$
or $e_{17}$ determines the class modulo $-1$.
These assertions survive deletion of any one column of prime
index at least eleven. This proves the count
$5\cdot8+2\cdot4=48$ and the required injectivity.

For simultaneous comparison, at $q=5,7$ let $s$ be the common
integer supplied by Lemma~\ref{lem:diagonal-level}. In the good case
$|s|\le5$, so congruence with either entry is equality.
In the multiplicative case $|s|=q+1$ exceeds the entries in absolute
value, while the differences have absolute value at most $12$.
They cannot be divisible respectively by two distinct primes at least
eleven. Thus the two references have the same row and agree in
the first two columns.

Use $q=13$ for rows one and two, and $q=17$ for all remaining rows.
These columns suffice by the sign calculation above. Suppose the
entries were opposite, of absolute value $A>0$.
At good reduction $|s|\le8$. The smaller of $|s-A|,|s+A|$
is at most eight and must vanish. The other equals $2A$ and has
no prime divisor above seven. At multiplicative reduction with
$q=13$ the possibilities for $A$ are five and four, so the smaller
difference is nine or ten. At $q=17$ the possibilities are
$A=2,4,6,8$. The smaller difference $18-A$ is a positive even
number at most sixteen. Again it cannot have a prime divisor above
seven. This proves compatibility without a search over pairs of
levels or pairs of twists. The proof uses only the trace table
and allows any collection of residual comparisons satisfying the
same local alternatives.
\end{proof}

\subsection{Combining the levels}

\begin{proof}[Proof of Theorem~\ref{thm:freylevel}]
For each $p\mid M$, apply \cite[Lemma~2.3 and Proposition~2.4]{FNS}
to $(x,y,z^{n/p})$. This gives an irreducible $F[p]$ and a twist
$F^{(d)}$ whose $p$-torsion is isomorphic to that of one of the
seven references. Moving the quadratic twist to the reference puts
$F[p]$ in comparison with a member of $\mathcal E$. Within that
isogeny class a change of representative preserves the $p$-torsion.
Indeed, an isogeny starting at the curve with irreducible module
has kernel meeting the $p$-torsion trivially or containing all of it.
In the second case factor out $[p]$ and continue until the isogeny
has degree prime to $p$.

Lemma~\ref{lem:separatetwists} makes the reference class independent of
$p$. Choose one representative, use the preceding isogeny argument at
each $p$, and combine the primary isomorphisms by the Chinese remainder
theorem. The same lemma gives uniqueness and
Lemma~\ref{lem:diagonal-level} gives the asserted trace congruences.
At $q\mid R$ they imply
\[
             M\mid q+1-\delta_q a_q(E),\qquad
             0<q+1-\delta_q a_q(E)\le(\sqrt q+1)^2 .
\]
If also $q\mid M$, the upper bound is strictly less than $2q$ for
$q\ge11$, forcing $M=q$. This proves the final two claims.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:freypower}]
For $p^r\Vert M_*$ with $r>1$, apply the local conductor analysis
in \cite[proof of Lemma~2.3 and Tables~1--3]{FNS} to $(x,y,z^{n/p})$.
Take a twist $G=F^{(d)}$ with
$d\in\{\pm1,\pm2,\pm3,\pm6\}$ and conductor $N_0 R$, where
$N_0$ is supported on $2,3$ and its exponents belong to
$\{0,1,5\}$ and $\{1,2,3\}$ respectively. If $2\mid z$ or $3\mid z$,
the twist is chosen multiplicative at that prime. These cases
cannot occur together by~\cite[Corollary~3.2]{FNS}. We impose (U)
for this choice.

We check the discriminants before applying prime-power lowering. For
$q\mid R$ we have $v_q(\Delta_{\min}(G))=n v_q(z)$, a multiple of
$p^r$, and $R$ is squarefree and coprime to $N_0$. At
$q=2,3$ dividing $z$, the identity $j(F)=1728y^3/z^n$ and
multiplicative reduction give the minimal orders $n v_2(z)-6$ and
$n v_3(z)-3$, respectively. Neither is divisible by $p$. For $q=2,3$
not dividing $z$, the short twisted model has discriminant
$-1728d^6z^n$, with orders in $\{6,12\}$ and $\{3,9\}$, respectively.
Minimalization subtracts a nonnegative multiple of twelve. Thus every
positive order at a prime of $N_0$ is prime to $p$.

In particular $p^2\nmid N_0R$, including when $p\mid z$. The curve
$G$ is semistable at $p$, so irreducibility implies the strong
irreducibility required in~\cite[Definition~1 and the following
paragraph]{DY}. In the multiplicative case at $p$, the Tate parameter
has valuation divisible by $p^r$. Over the unramified splitting field
its Kummer class modulo $p^r$ is represented by a unit, as required
for the finite flat condition. This observation also follows by
removing the $p^r$-th power of a suitable power of a uniformizer.

By (U) the unique coefficient prime is unramified since the
coefficient field is $\mathbb Q$. Lemma~\ref{lem:separatetwists}
already shows that two eligible rational classes represented in
$\mathcal E$ cannot collide at $p$. Condition (U) additionally
excludes any competing newform outside this list.

The hypotheses of~\cite[Theorem~2]{DY} now give $G[p^r]\simeq A[p^r]$
for a rational curve $A$ of that newform. In this application
the residual coefficient field is $\mathbb F_p$ and the unique prime
of the rational coefficient ring above $p$ is $(p)$. Thus the modulus
in the conclusion of the lowering theorem really is $p^r$,
with no residue-degree or ramification conversion. Twisting back gives
$F[p^r]\simeq A^{(d)}[p^r]$. Passing to a representative in $\mathcal E$
causes no loss of precision. Indeed for isogenous rational curves with
irreducible residual module one can choose an isogeny of degree prime
to $p$. Starting on the curve with irreducible module, if the kernel meets
the $p$-torsion nontrivially, irreducibility
forces it to contain that whole torsion subgroup, and one can factor out
$[p]$ until the degree is prime to $p$.

After this step the references agree at every residual prime
by Lemma~\ref{lem:separatetwists}. These prime-to-$p$ isogenies
transport the $p^r$-torsion isomorphisms to a single representative.
Combining them and repeating the local argument for $M_*$ proves
the claim.
\end{proof}

\subsection{Growth with the level under two analytic inputs}
For clarity, write $N_A$ for the conductor of a rational elliptic curve
$A$, and $R_E(A)=\prod_{q\mid N_A,\ q\nmid N_E}q$. For a fixed
reference $E$ the two inputs used in the following corollary are
as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For fixed $a>0$ and sufficiently large $P$, there are
$O_{a,E}(1)$ rational isomorphism classes of curves $A$ nonisogenous
to $E$ over $\mathbb Q$ with $R_E(A)\le P^a$ and some isomorphism
$A[m]\simeq E[m]$ for an integer $m\ge P$.
\item For $m$ sufficiently large in such a congruence between
nonisogenous curves, one has $R_E(A)>m^{77/25}$ if $E$ has no CM,
and $R_E(A)>m^{88/25}$ if $E$ has CM.
\end{enumerate}
These are the fixed-source specializations of
\cite[Theorems C(ii) and D]{R4}. The bounds there on $N_E$ are
automatic for each fixed reference once the lower threshold grows.
We take both assertions as hypotheses. In particular, the argument
makes no assumption of a uniform isogeny threshold.

\begin{corollary}\label{cor:level-growth}
Assume the respective analytic assertions of \cite[Theorems C and D]{R4}.
For sufficiently large $M$ one has
\[
 R>M^{77/25}\quad\text{if $E$ has no complex multiplication},\qquad
 R>M^{88/25}\quad\text{otherwise}.
\]
For each fixed $a>0$ there are $O_a(1)$ distinct pairs $(x,y)$ as above
satisfying $M\ge P$ and $R\le P^a$, for all sufficiently large $P$.
Consequently $M\le X$ and $R\le M^a$ give $O_a(\log\log(3X))$
distinct pairs with $M>1$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:level-growth}]
The reference belongs to a finite list. For large $M$ an isogeny is
impossible, since the union of the rational isogeny classes contains
only finitely many rational $j$-invariants, whereas
$h(j(F))\ge n\log 2-\log1728$ by coprimality. Here $h$ is logarithmic
height. Indeed the denominator of $j(F)$ in lowest terms is
$|z|^n/\gcd(|z|^n,1728)$ and $n\ge M$. We verify that the product
of new bad primes
$R_E(F)$ of~\cite{R4} equals $R$ without an extra factor at $2,3$.
Fix any prime $p\mid M$. Then $F[p]\simeq E[p]$.
At $q=2,3$ with good reduction of $E$, a potentially good $F$ must
have good reduction since its finite inertia has order dividing $24$
and injects modulo $p$. A ramified quadratic twist of multiplicative
reduction cannot have trivial residual inertia at these primes, and
multiplicative reduction is impossible since $-v_q(j(F))$ is
$n v_q(z)-v_q(1728)$ and is prime to $p$. Thus $R_E(F)=R$, and
Theorem D applies directly.

Theorem C(ii) applies since the maximal linear level is at least $M$.
It bounds the number of rational isomorphism classes of $F$ after
summing over the finite set of references. From $j(F)/1728=y^3/z^n$
in lowest terms one recovers $(y^3,z^n)$ up to simultaneous sign,
and $x^2=z^n-y^3>0$ determines that sign. There are at most two
choices for $x$. Finally cover $M$ by successive intervals
$[P,P^2)$ and apply the preceding count with $2a$. Bounded $M>1$
and bounded $R$ give finitely many curves by Shafarevich finiteness.
\end{proof}

\begin{remark}
The growth and counting conclusions use two analytic results of a
research draft. Their proofs are separate from the trace argument.
Under (U) they hold also for $M_*$.
For instance $n=11^2\cdot13$ gives $M=143$, so the prime-level test
requires $q\ge121$ for every prime $q\mid z$ outside $\{2,3\}$.
It also excludes $11$ and $13$ from the base. Under (U) at $11$,
$M_*=1573$ improves the lower bound to $1495$.
These necessary conditions leave bases of unbounded size.
\end{remark}

\subsection{Numerical consequences for the support}
For a divisor $m>1$ of $M$, or of $M_*$ under (U), define $b_m$
to be the first prime $q>578$ for which one of the seven reference
traces satisfies $m\mid q+1-a_q$ or $m\mid q+1+a_q$.
These two signs suffice for all twists. For composite $m$ the single
test on the difference of squares would be weaker.
\begin{corollary}\label{stmt:r6:24}
Under the conductor enumeration of Theorem~\ref{thm:eight} and the
respective level hypotheses, $R\ge b_m$ for the entries displayed.
\[
\begin{array}{c|rrrrr|rrrr}
m&143&187&221&341&403&961&1331&2197&29791\\\hline
b_m&701&587&829&653&857&941&1303&4409&89449
\end{array}
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:24}]
Here $n\ge11$ and $R>578$ by Corollary~\ref{cor:cutoffs}.
If $R$ is prime the conclusion follows from the trace condition.
If $R$ has at least two prime factors, $R\ge(\sqrt m-1)^4>b_m$
in each entry. For the finite values of $b_m$ compute
\[
 a_q=-\sum_{x\bmod q}
 \left(\frac{(a_1x+a_3)^2+4(x^3+a_2x^2+a_4x+a_6)}q\right)
\]
on the seven models, using the Legendre symbol with value zero at zero.
The coefficient tuples in table order are
\[
\begin{gathered}
(0,0,1,0,-7),\ (1,-1,0,12,8),\ (0,1,0,-2,0),\ (0,0,0,3,0),\\
(0,0,0,-3,6),\ (0,0,0,-24,48),\ (0,0,0,24,-16).
\end{gathered}
\]
There are $17\,982$ primes from $5$ through $200\,000$. The GPU
calculation used modular powering on $11\,967\,205\,656$ character
arguments. An independent CPU calculation used a residue table and
finite differences for the cubic. The two arrays of $125\,874$
traces had identical SHA-256 digests.
\end{proof}

\subsection{A uniform reduction to short intervals}
The large character table is convenient for many queries at once.
There is a smaller certificate for a prescribed level, with an
analytic lower bound even without the conductor catalogue.
\begin{proposition}\label{prop:win}
Let $m\ge143$ divide $M$, or $M_*$ under the hypothesis of
Proposition~\ref{prop:freypower}. For $j\ge1$ put
\[
 I_j(m)=[jm+1-2\sqrt{jm},\ jm+1+2\sqrt{jm}].
\]
Each prime $q\mid R$ lies in some $I_j(m)$. In that interval
a necessary condition, for the same reference row at every $q$,
is $|a_q|=|q+1-jm|$ for the corresponding $j$.
For $1\le j\le6$ the intervals are disjoint and precede all later
intervals. Thus to find the first qualifying prime above $578$
through these intervals it suffices to consider at most
$6+4\sqrt m\sum_{j=1}^6\sqrt j$ integers.
If $R>578$ and the least qualifying prime in the first six intervals
above $578$ is $b$, then $R\ge b$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:win}]
A positive multiple $jm=q+1-\delta_q a_q(E)$ lies between
$(\sqrt q-1)^2$ and $(\sqrt q+1)^2$ by Hasse. Solving for $q$
gives the displayed intervals. Quadratic twisting preserves absolute
traces. For adjacent intervals through $j=6$, the separation condition
is $\sqrt m>2(\sqrt j+\sqrt{j+1})$, true at $m=143$ and hence
thereafter. The left endpoints increase for all $j$. The count follows
by adding one to each length. If $R$ has two or more prime factors,
then $R\ge(\sqrt m-1)^4>6m+1+2\sqrt{6m}$ for $m\ge143$
(for example $\sqrt m-1>0.9\sqrt m$).
Otherwise $R$ is prime and the assertion follows from the test.
\end{proof}
In particular the interval assertion for each prime requires no
enumeration of conductors. The hypothesis $R>578$ used to pass
to the product is supplied by Corollary~\ref{cor:cutoffs} as before.

\begin{table}[htbp]
\centering
\caption{First admissible prime above $578$. Rows are numbered
from one as in Table~\ref{tab:freylevel}.}\label{tab:win}
\begin{tabular}{rrrrrr}
\toprule
$m$& last $j$ & primes tested & $b_m$ & row & $a_{b_m}$\\
\midrule
143 & 5 & 23 & 701 &5& 13\\
961 & 1 & 18 & 941 &5& 19\\
29791 & 3 & 261 & 89449 &7& $-77$\\
46189 & 4 & 460 & 184733 &5& 22\\
161051 & 5 & 1034 & 804317 &5& 937\\
1062347 & 5 & 2318 & 5310313 &7& 1421\\
923521 & 4 & 1652 & 3695009 &5& $-926$\\
1030301 & 1 & 274 & 1029199 &5& $-1101$\\
\bottomrule
\end{tabular}
\end{table}

For each row of Table~\ref{tab:win} we tested all primes exceeding
$578$ in the indicated initial intervals, including the entire last
one. Integer endpoints are $jm+1\pm\lfloor\sqrt{4jm}\rfloor$.
We computed the seven sums displayed above, in increasing prime
order, and took the first match for either sign. The first three
rows repeat earlier results. The levels $46189=11\cdot13\cdot17\cdot19$
and $1062347=23\cdot46189$ need only the squarefree comparison.
The other new rows $11^5,31^4,101^3$ use the prime-power assumption
when transferring the test to a Frey curve. The minima are finite
computations. Membership in a window, and even equality of the
absolute traces, does not produce a solution to the Fermat equation.

\subsection{Several support primes with a common reference}
For a row $i$ of Table~\ref{tab:freylevel} let $\mathcal P_i(m)$
contain all primes $q\ge5$ with $m\mid q+1-a_q(E_i)$ or
$m\mid q+1+a_q(E_i)$. Let $D_s(A)$ be the product of the first $s$
distinct primes in $A$, or infinity if there are too few. Put
\[
 B_s(m)=\min_{1\le i\le7}D_s(\mathcal P_i(m)),\qquad
 A_s(m)=D_s\Big(\bigcup_i\mathcal P_i(m)\Big).
\]
\begin{proposition}\label{prop:support}
If $m>1$ divides $M$, or divides $M_*$ under \textup{(U)}, and
$\omega(R)\ge s$, then $R\ge B_s(m)\ge A_s(m)$.
For all $1058$ composite integers $143\le m\le10000$ coprime
to $210$, both minima for $s=2,3$ can be determined using only
$q\le400000$. The numbers of strict improvements are
\[
\begin{array}{c|r|rr}
 &\text{levels}&B_2>A_2&B_3>A_3\\ \hline
 \text{squarefree}&991&762&948\\
 \text{all}&1058&818&1011
\end{array}
\]
For example $B_2(2227)=4507\cdot15581=70223567$, while
$A_2(2227)=5189203$. At $m=6191$ the bound for three primes
increases from $1893758274871$ to $162410097362687$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:support}]
Theorem~\ref{thm:freylevel} supplies the same twist of the same
row at all support primes. The two-sign test absorbs the twist.
Minimizing over rows proves the first assertion. No conductor
catalogue is used. Sieve the primes through $400000$, deleting
two and three, and compute the seven character sums above.
For each $m$ test both congruences at every entry, in increasing
order of $q$. Record the first three qualifying primes per column
and for their union, counting each prime only once.
If a column ends early complete it with consecutive integers
starting at $400001$, lower bounds for any missing entries.
For each $s$ the minimizing product used only actual primes in the
list, proving exactness even if other columns were truncated.
The two examples are attained in row five, with $6217,136603,191237$
for the second one. Independent evaluations of the $237006$ traces
over $33858$ primes, by modular powering and by finite differences
with a quadratic-residue table, gave identical SHA-256 hashes.
Each used $45\,212\,310\,682$ character evaluations.
\end{proof}
Attainment in a column does not imply existence of a Frey curve.

\section{Cubic reciprocity and the exponent thirteen}
\label{sec:fermat-reciprocity}

Consider
\[
 x^2+y^3=z^{13},\qquad xyz\ne0,\quad \gcd(x,y,z)=1,
 \qquad j=1728 y^3/z^{13}.
\]
We use the descent in M.~Jaswal, \emph{New exponents for the generalized
Fermat equation $x^2+y^3=z^n$}, 1 October 2026,
DOI \href{https://doi.org/10.5281/zenodo.23088578}{10.5281/zenodo.23088578},
cited as~\cite{J} below.
We separate three issues in its application. They are the image of the
Selmer group at the bad places, the kernel of this restriction, and
the effect of the kernel on division of global points. The first admits
a description by units alone under a finite rank test. This yields
additional restrictions on the prime divisors of $z$ independently of
spectral height comparisons.

\subsection{Inputs and their verification status}
The external inputs for the reduction are \cite[Theorem~16.1,
Lemma~16.2 and Proposition~16.3]{J}, based in part on N.~Freitas,
B.~Naskr\k{e}cki and M.~Stoll, \emph{The generalized Fermat equation
with exponents $2,3,n$}, Compos. Math. 156 (2020), 77--113.
For one of the four curves in Table~\ref{tab:thirteen-units}, a twist
of the Frey curve has the same $13$-torsion as $E$, and there is a
point $Q$ on a twist of $X_1(13)$ with invariant $j$. Set
\begin{align*}
 \Phi(v)&=(v^2+3v+9)(v^4+3v^3+5v^2-4v-4)^3,\\
 G_j(v)&=\Phi(v)-j(v-1),\qquad G_{j(E)}(v_0)=0,\qquad K=\mathbb Q(v_0),\\
 d&=(v_0+2)^2+4,\qquad F=K(\omega),\qquad L=F(Y_1),\qquad
 dY_1^2=3\omega-1,
\end{align*}
where $\omega$ is a primitive cube root of unity. The degrees of
$K,F,L$ over $\mathbb Q$ are $14,28,56$, respectively, and $K$ is
the field of a line in $E[13]$. Write $\tau$ for the involution of
$L/F$. A superscript $-$ means the $(-1)$-eigenspace for $\tau$.
Use additive notation for classes modulo cubes. Let $S$ comprise the
places above $2,3,13$, writing $S_D$ for the primes in a field $D$.

The twist maps to the conic $dY^2=(v+2)^2+4$ with
$j=\Phi(v)/(v-1)$. The Jacobian $J$ of the twist of $X_1(13)$ has the endomorphism
$\lambda=1-\sigma$, for the diamond automorphism $\sigma$ of order
three. With $Q_0$ above $(v_0,1)$ and $\iota$ the involution changing
the sign of $Y$, let $\delta(Q)$ be the Kummer class of
$[Q-\iota Q_0]$, and $a=\delta(Q_0)$. The descent identifies the
Selmer group with those classes of
\[
 V=\{b\in L^\times/L^{\times 3}: v_{\mathfrak P}(b)
          \equiv0\pmod 3\ \text{for }\mathfrak P\notin S_L\}^-
\]
whose restrictions belong to the local images $W_v$ of $J(K_v)$
at $v\in S_K$. Put $U=(\mathcal O_{L,S}^{\times}/
\mathcal O_{L,S}^{\times 3})^-$, and write $U_W$ for the classes
in $U$ satisfying those same local conditions.

\begin{table}[htbp]
\centering
\caption{Unit computations used from \cite[pp.~101--104 and Tables
S32, S33, S35]{J}. Dimensions are over $\mathbb F_3$. The last column
lists the allowed restrictions at $3$, with the restriction symbol
on $a$ suppressed.}\label{tab:thirteen-units}
\small
\begin{tabular}{lrrrrl}
\toprule
$E$ & $\#S_L$ & $\dim U$ & $\dim U_W$ &
$\dim\operatorname{loc}_3 U_W$ & Classes at $3$\\
\midrule
$96\mathrm{a}1$  &15&18&4&4& $-a$\\
$864\mathrm{a}1$ &17&20&2&2& $0,a$\\
$864\mathrm{b}1$ &19&20&4&4& $0,a$\\
$864\mathrm{c}1$ &19&20&2&2& none\\
\bottomrule
\end{tabular}
\end{table}

We take the unit bases, local image computations, ranks and tests of
the $3$-adic residue discs reported in \cite{J} as explicit computational
inputs. These have not been independently replayed here. Their logical
independence from the class-number assumption follows from the proof of
\cite[Proposition~16.4]{J}. The reported elements have their support checked
by exact factor valuations. Full rank of their cubic residue characters
at auxiliary primes proves independence, and Dirichlet's theorem gives
the dimension $28+\#S_L$ before projection. The local bases use
the dimensions in \cite[(16.2)]{J}. Restricting the resulting matrices to
the unit subspace and comparing their images with the local discs
requires no assertion that $U=V$. The paper uses a class-number
hypothesis to make that identification. We only use the listed
computations on $U$.

\subsection{The full local image from units}

\begin{lemma}\label{lem:unit-image}
In the notation above suppose that $\operatorname{loc}_3$ is injective
on $U_W$. Then
\[
 \operatorname{loc}_S V=\operatorname{loc}_S U,\qquad
 V=U\oplus D,\qquad
 \operatorname{Sel}_\lambda(J/K)=U_W\oplus D,
 \qquad D=\ker(\operatorname{loc}_S|_V).
\]
The ideal map identifies $D$ with $\operatorname{Cl}_{S}(L)[3]^-$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:unit-image}]
An element of $U$ locally zero at $S$ lies in $U_W$ and is zero by the
rank test. Equip the direct sum of $L_{\mathfrak P}^{\times}/
L_{\mathfrak P}^{\times 3}$ for $\mathfrak P\in S_L$ with the sum
of the cubic Hilbert symbol pairings, identifying $\omega$ with
$1\in\mathbb F_3$. This pairing is alternating and perfect by local
reciprocity. Since $\tau$ fixes $\omega$, its two eigenspaces are
orthogonal, so the form remains perfect on the minus space $B$.
The plus space is the corresponding sum for $F$, by restriction and
norm, since $2$ is invertible modulo $3$. The local dimension at a
prime $\mathfrak P$ is $2$, augmented at $3$ by
$[L_{\mathfrak P}:\mathbb Q_3]$. Subtracting the dimensions for $F$
and using the unit theorem in both totally complex fields gives
\[
 \dim B=28+2(\#S_L-\#S_F)=2\dim U.
\]
To see the numerical constant, the ranks of the $S$-unit groups of
$L,F$ are $27+\#S_L$ and $13+\#S_F$. Both fields contain $\mu_3$,
so adjoining the torsion contribution adds one to each dimension.
The plus part identifies with the smaller field by the restriction
and norm maps. Subtracting gives $\dim U=14+\#S_L-\#S_F$.
For two classes in $V$, their local symbols away from $S$ vanish
because both are represented by units there and the residue
characteristic is different from $3$. The infinite places are complex.
Hilbert reciprocity therefore makes $\operatorname{loc}_S V$ isotropic.
It contains the half-dimensional subspace $\operatorname{loc}_S U$,
which proves equality. Subtract the unique matching unit from each
element of $V$. This gives the two decompositions since the Selmer
conditions depend only on the local tuple. Finally, taking the ideal
cube root outside $S$ gives an exact sequence
\[
 0\longrightarrow U\longrightarrow V\longrightarrow
 \operatorname{Cl}_{S}(L)[3]^-\longrightarrow0 .
\]
Indeed, a principal cube of an $S$-ideal provides a representative,
and the kernel consists of units modulo cubes. Projection by
$(1-\tau)/2$ is exact. This proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:residual-13}
Subject to the stated descent and unit computations, the following
are the only remaining possibilities. No class-number hypothesis is
needed for this restriction.
\begin{center}
\begin{tabular}{lll}
\toprule
$E$ & Required disc & Consequences\\
\midrule
$96\mathrm a1$ & $j=3^{-10}t^{-13},\ 0\ne t\in3\mathbb Z_3$ &
$9\mid z$\\
$864\mathrm a1$ & $j\in-216+3^7\mathbb Z_3$ &
$x\equiv\pm3\pmod{27},\quad z\equiv-1\pmod 9$\\
$864\mathrm b1$ & $j\in-13824+3^6\mathbb Z_3$ &
$v_3(x)=1,\quad z\equiv1\pmod 9$\\
\bottomrule
\end{tabular}
\end{center}
In the last two cases $\delta(Q)=c a+b$ for $c\in\{0,1\}$ and
$b\in D$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:residual-13}]
Lemma~\ref{lem:unit-image} gives the same local tuples as those tested
on the units in \cite[Proposition~17.4]{J}. The fourth curve has none.
The other discs are exactly the surviving ones in that comparison.
The equality of classes modulo $D$ follows from injectivity on $U_W$.
In the first case $v_3(t)=v_3(z)-1$. In the last two, $v_3(j)=3$
forces $3\nmid yz$. Since $x^2/y^3=1728/j-1$, division in
$\mathbb Z_3$ yields, respectively,
\[
 x^2/y^3\equiv-9\pmod{81},\qquad
 x^2/y^3\equiv-9/8\pmod{27}.
\]
Thus $v_3(x)=1$ and $y^3\equiv-1,1$ modulo $9$, respectively,
by reduction after dividing by $9$ and the list of unit cubes.
In the first of these two cases $(x/3)^2\equiv1\pmod 9$.
Finally $z^{13}\equiv z\pmod 9$ for units.
\end{proof}

\subsection{A restriction at a positive density of primes}
\begin{theorem}\label{thm:positive-cusp}
Fix $E=864\mathrm a1$ or $864\mathrm b1$, and retain the inputs of
Proposition~\ref{prop:residual-13}. There is a set of rational primes
of positive natural density, depending on $E$ alone, such that
\[
 q\equiv1\pmod{13},\qquad a_q(E)\equiv2\pmod{13},\qquad q\nmid z
\]
for every solution in that branch. In particular these primes pass the
usual necessary trace test $a_q(E)^2\equiv(q+1)^2\pmod{13}$ for
divisors of $z$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:positive-cusp}]
Let $H=\mathbb Q(E[13])$ and
$T=L(\sqrt[3]{\langle a,D\rangle})$, adjoining cube roots of a basis.
The nonzero restriction of $a$ at $3$ is part of the known-point
calculation of \cite[Proposition~16.4 and Table~14]{J}, so $a\notin D$.
Kummer theory gives an automorphism in $\operatorname{Gal}(T/L)$
acting trivially on all cube roots from $D$ and nontrivially on a cube
root of $a$.

We check that $T\cap HL=L$. The extension $T/F$ is Galois, and a lift
of $\tau$ acts by inversion on $\operatorname{Gal}(T/L)$ by the Kummer
pairing. On the other hand $HL/F$ is Galois, and its group embeds in
a product of the stabilizer of a line in $\mathrm{GL}_2(\mathbb F_{13})$
and a group of order two. Indeed $K\subset H$ fixes the chosen line.
The commutator subgroup of such a product lies in the upper unipotent
group of order $13$, in a basis adapted to the line. Hence on every
elementary abelian $3$-quotient of $\operatorname{Gal}(HL/L)$ preserved
by $\tau$, conjugation by a lift of $\tau$ acts trivially. Applied to
the intersection, the actions agree only on the trivial group.

Extend the selected automorphism by the identity on $HL$ and then to
a Galois closure over $\mathbb Q$. Chebotarev's theorem gives a set of
positive natural density with this Frobenius conjugacy class. For each
such prime choose a prime of the closure giving the selected element.
The prime splits completely in $H$, proving the two congruences.
At the resulting prime of $L$ all classes of $D$ vanish locally while
$a$ does not, by the unramified Kummer criterion. We omit the finitely
many bad primes of the fields, models, and cusp divisors, and $2,3,13$.

Suppose $q\mid z$. Primitivity gives $v_q(j)<0$. The point $Q$ then
reduces to a cusp. Away from the finite exceptional set, the marked
curve is smooth and proper, and the reduced cusp divisor is finite
\'etale. The reduction lifts to a cusp $C$ over the same completion.
The class $[Q-C]$ is in the kernel of reduction of the Jacobian, on
which $\lambda$ is invertible since $\lambda^2=-3\sigma$ and
$q\ne3$. By \cite[Lemma~17.8]{J} the class $[C-\iota C]$ has order
dividing $19^2$. As $C+\iota C\sim Q_0+\iota Q_0$, this gives
$2\delta(C)=a$ in the local Kummer group. Consequently
$\delta(Q)=-a$ locally. Explicitly,
$2[C-\iota Q_0]=[C-\iota C]+[Q_0-\iota Q_0]$ in the Jacobian.
The first term dies in the exponent-three quotient, and $2^{-1}=-1$
in $\mathbb F_3$. Proposition~\ref{prop:residual-13} instead gives
$0$ or $a$ at the chosen prime, a contradiction.
\end{proof}

\subsection{A finite test using individual ideal relations}
\begin{lemma}[Local vanishing of the descent ambiguity]\label{lem:killD}
For $b\in D$, the local class of $b$ is trivial at every prime
outside $S_L$ whose $S_L$-ideal class has order prime to three.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:killD}]
The field $L$ contains the cube roots of unity. Since $S_L$
contains the primes over three, divisibility by three of all the
valuations of $b$ outside $S_L$ makes $L(\sqrt[3]{b})/L$ unramified
there. The extension splits at $S_L$ by the definition of $D$.
The Artin map therefore factors through the $S_L$-ideal class
group. Its image has order dividing three, so each indicated
Frobenius is trivial. Splitting at such a prime is equivalent to
$b$ being a local cube.
\end{proof}

The finite calculations below take as an additional input the individual
ideal relations in \cite[proof of Proposition~16.5 and Table~S34]{J}.
For $864\mathrm a1$ and $864\mathrm b1$ these imply that every prime
of norm at most $4931$ and $4888$, respectively, has class of
$2$-power order. For $864\mathrm a1$ the three auxiliary classes
are killed by $4,4,2$ and for $864\mathrm b1$ the single class is
killed by $2$. The claimed ideal equalities are exact computations.
GRH is used in \cite{J} to prove generation by primes below the bounds.
We use only the individual relations, which have not been replayed
here.

Choose a prime $q\equiv1\pmod3$ below the relevant bound, $q\ne13$.
A simple root $v_0$ of $G_{j(E)}$ modulo $q$, a primitive cube root
$\omega$, and a nonzero solution $s$ of $ds^2=3\omega-1$ with
$d\ne0$ give by Hensel lifting a prime of $L$ of norm $q$. Define
\[
 m_0=\frac{v_0+2}{d},\qquad
 m_1=\frac{s-1}{3\omega-v_0},\qquad
 m_2=\frac{-s-1}{3\omega-v_0},\qquad
 A(m)=\left(\frac{m-m_1}{m-m_2}\right)^{(q-1)/3}.
\]
\begin{lemma}[Local slope obstruction]\label{lem:slope13}
Assume the above ideal relations. Define
\[
 \mathcal M=\{(u-1)/(1-v_0):du^2=13\}
        \cup\{u:du^2=1\}\subset\mathbb F_q .
\]
Require all denominators and all ratios evaluated by $A$ to be
nonzero. If $A(m_0)\ne1$ and $A(m)=A(m_0)^2$ for every
$m\in\mathcal M$, then $q\nmid z$ on the specified branch.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:slope13}]
By \cite[Proposition~16.3(d)]{J}, the local class of $Q$ is
represented by the ratio in $A$ for $m=(Y-1)/(v-v_0)$. At $Q_0$
the tangent gives $m_0$. Lemma~\ref{lem:killD} kills $D$ at
the chosen prime, so Proposition~\ref{prop:residual-13} permits
only $1$ and $A(m_0)$ as cubic characters of that ratio.

Suppose $q\mid z$. The pole of $j=\Phi(v)/(v-1)$ forces $v$
to reduce to $1$ or $\infty$, since $\Phi$ is monic and integral.
At $1$ the conic gives $dY^2=13$ in the residue field. At
$\infty$ division by $v^2$ gives $d(Y/v)^2=1$ there and the
slope reduces to $Y/v$. Thus $m$ reduces to a member of $\mathcal M$.
Its character is $A(m_0)^2$, distinct from both allowed values
because $A(m_0)$ has order three.
\end{proof}

\begin{center}
\small
\begin{tabular}{lrrrrrrrrr}
\toprule
$E$ & $q$ & $v_0$ & $\omega$ & $s$ & $m_0$ & $m_1$ & $m_2$ &
$\mathcal M$ & $A(m_0)$\\
\midrule
$864\mathrm a1$&19&13&7&1&15&0&14&$\{1,18\}$&11\\
$864\mathrm b1$&67&12&37&15&53&13&33&$\{60,62\}$&37\\
\bottomrule
\end{tabular}
\end{center}

For example the first row gives $A(m)=7$ at both slopes, whereas
$1$ and $11$ are allowed. We computed in $\mathbb F_q$ with exact
integer operations. The test excluded $34$ primes on $864\mathrm a1$
and $26$ on $864\mathrm b1$ among primes passing the trace test on
the corresponding branch. To combine the branches we used the models
$Y^2=X^3+X^2-2X$, $Y^2=X^3-3X+6$ and $Y^2=X^3-24X+48$ in the order
of Proposition~\ref{prop:residual-13}. For $q\mid z$, $q\nmid 78$,
the twisted Frey curve has multiplicative reduction, so comparison of
its semisimplification with $E[13]$ requires
$a_q(E)^2\equiv(q+1)^2\pmod{13}$. Quadratic twisting has no effect
on the squared trace.

\begin{corollary}\label{stmt:r6:16}
Under the specified external inputs, none of the following $52$ primes
can divide $z$. Each passes the squared trace condition in at least one
remaining branch.
\[
\begin{gathered}
19,67,73,109,181,241,277,349,379,499,523,607,619,739,769,967,\\
1471,1489,1579,1747,1759,1801,1861,1933,1993,2113,2377,2473,\\
2557,2617,2671,2683,2857,2971,3163,3217,3229,3271,3463,3583,\\
3607,3673,3733,4051,4093,4219,4519,4561,4591,4603,4723,4789 .
\end{gathered}
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:16}]
Compute each trace by the negative sum of the quadratic character of
the cubic polynomial in the corresponding model, including zero.
Keep primes failing the trace condition at $96\mathrm a1$, passing
it at one or both of the other curves, and admitting the above
witness at every curve where it passes. The supplied integer
calculation lists the triples of traces and all slope witnesses.
For instance, at $739$ the traces are $(20,12,12)$ and both
conductor-$864$ branches require the slope test.
\end{proof}

\subsection{Remaining global condition}
The local image calculation does not imply $D=0$. In fact
the global divisibility step only needs control of the part of
$D$ arising from rational points over $K$.

\begin{proposition}[A sufficient global test]\label{prop:global13}
Under the inputs of Proposition~\ref{prop:residual-13}, write
$\mathcal K$ for the image of $J(K)/\lambda J(K)$ in $V$
under the Kummer injection. Then
\[
 \ker\!\left(J(K)/\lambda J(K)\longrightarrow
         \bigoplus_{v\mid3} J(K_v)/\lambda J(K_v)\right)
 \simeq \mathcal K\cap D .
\]
In particular the kernel vanishes if
$\operatorname{Cl}_{S}(L)[3]^-=0$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:global13}]
The Kummer injections commute with restriction, so this kernel
identifies with the elements of $\mathcal K$ whose restrictions
above three vanish. Every such element has a unique expression
$u+b$ with $u\in U_W$ and $b\in D$ by
Lemma~\ref{lem:unit-image}. The restrictions of $b$ at all places
in $S_L$ vanish by definition. Injectivity of $\operatorname{loc}_3$
on $U_W$ gives $u=0$. Conversely, every element of $\mathcal K\cap D$
restricts to zero above three. The last assertion follows from
the ideal description of $D$ in the same lemma.
\end{proof}

Assume the other inputs in \cite[Sections~16--17]{J}. Vanishing
of $\mathcal K\cap D$ for each of the three remaining curves then
permits each global division required in \cite[Lemma~17.6]{J},
using the recorded trivial intersection with local torsion classes.
Likewise, when $Q$ is compared to $c[Q_0-\iota Q_0]$, the difference
of Kummer classes vanishes above three and hence globally under
this condition. The disc and logarithm exclusions
\cite[Propositions~17.7 and 17.9]{J} then apply with unchanged
local images. Neither the finite exclusions nor the
positive-density argument establishes this vanishing.

\subsection{One positive-density set for all three curves}
\label{subsec:joint-13}

The simultaneous conclusion requires controlling the dependence
between the division fields. Write $E_0,E_1,E_2$ for
$96\mathrm a1$, $864\mathrm a1$, $864\mathrm b1$, respectively.
Index the fields and classes of the preceding argument accordingly.

\begin{theorem}\label{thm:joint-cusp}
Assume the descent and unit inputs of
Proposition~\ref{prop:residual-13}, including the nonzero
restrictions of $a_1,a_2$ at $3$. There is a set of rational primes
of positive natural density on which
\[
 q\equiv1\pmod{13},\qquad
 (a_q(E_0),a_q(E_1),a_q(E_2))\equiv(0,2,2)\pmod{13},
\]
and no member divides the base of any primitive nonzero solution
of $x^2+y^3=z^{13}$. Writing $r=\dim D_1+\dim D_2$, a lower bound
for the density is
\[
 \frac{182}{8\cdot12\cdot 2184^3}\,\frac{4}{3^{r+2}}.
\]
This result does not require the small-ideal certificates.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:joint-cusp}]
\emph{Independence on the special linear groups.}
Put $H_i=\mathbb Q(E_i[13])$, $H=H_0H_1H_2$ and
$G=\mathrm{SL}_2(\mathbb F_{13})$. The image over $\mathbb Q$ in the three
linear groups contains $G^3$. Here is a check by small Frobenius
elements. Each row singles out the unique index $i$ for which the
characteristic polynomial has a repeated root modulo $13$.
The last column is the complete set of roots of $G_{j(E_i)}$ modulo
the auxiliary prime $p$.
\[
\begin{array}{c|rrr|r|r|r}
 p&a_p(E_0)&a_p(E_1)&a_p(E_2)&i&j(E_i)\bmod p&\text{roots}\\ \hline
 43&4&-6&12&0&12&\{23\}\\
 17&-6&4&-2&1&5&\{10\}\\
 29&2&-2&-8&2&9&\{11\}
\end{array}
\]
The traces are obtained by character sums as above. The indicated
roots are simple, with derivatives $10,4,16$ respectively. Since
$p\ne13$ and $j(E_i)\not\equiv0,1728\pmod p$, the geometric
fibre of $X_0(13)$ at this invariant consists of the fourteen lines
of $E_i[13]$. In particular Frobenius is not scalar on this factor.
Equivalently, if it were scalar then all fourteen roots would lie
in $\mathbb Q_p$ and reduce to the unique simple root of the monic
polynomial, which contradicts uniqueness of the Hensel lift.

Raising each Frobenius to the power $13^2-1=168$ kills the two
semisimple components and leaves a nontrivial unipotent on component
$i$. Its powers give the full root group fixing its line. The line
orbit has size fourteen by the degree of $K_i$, so a conjugate gives
a second such group fixing a distinct line. In a basis on these
two lines they generate $G$ by elementary matrices. This proves
the asserted containment factor by factor.

\emph{Two independent sign changes.}
Let
\[
 M_0=\mathbb Q(\omega,\sqrt{3\omega-1},\sqrt{3\omega^2-1}),
 \qquad M=HM_0 .
\]
The extension $M_0/\mathbb Q$ is Galois of degree at most eight
and of $2$-power order. Since $G$ is perfect, $G^3$ acts on $M$
by elements fixing $M_0$. Indeed $G^3$ has trivial image on
$H\cap M_0$. For $i=1,2$, the quadratic subcover of
$X_1(13)\to X_0(13)$ is given by $y^2=(v+2)^2+4$ (Freitas,
Naskr\k{e}cki and Stoll, Section~8.1). On the fibre of a line,
the action on generators modulo sign is through
$\mathbb F_{13}^{\times}/\{\pm1\}$. Its quotient of order two is
the quadratic character of the multiplier on the line. It follows
that $\sqrt{d_i}\in H_i$, so $L_i\subset M$. In a basis beginning
on this line the matrix $\operatorname{diag}(2,2^{-1})$ on factor
$i$ fixes $K_i$ and negates $\sqrt{d_i}$ since $2^6=-1$ modulo
$13$. With the identity on the other factors and on $M_0$, this
gives an automorphism $s_i$ inducing $\tau_i$ on $L_i$ and fixing
the other $L_j$ pointwise.

\emph{Persistence of the Kummer classes.}
For $i=1,2$ put $A_i=\langle a_i,D_i\rangle$, and
$T_i=L_i(\sqrt[3]{A_i})$. We claim $M\cap T_i=L_i$.
The factors $G$ on the two indices distinct from $i$ act trivially
on $L_i$ and are perfect, so they die in every abelian quotient of
$\operatorname{Gal}(M/L_i)$. Modulo these two factors the group
$\operatorname{Gal}(M/F_i)$ embeds in the product of a Borel subgroup
at index $i$ and $\operatorname{Gal}(M_0/\mathbb Q)$. In fact, an
element in the projection kernel acts trivially on $H_i$ and $M_0$,
and has determinant one in the other two factors by the common
cyclotomic determinant. The commutator subgroup of this product has
order prime to three. Thus $s_i$ acts trivially by conjugation on
$\operatorname{Gal}((M\cap T_i)/L_i)$. Indeed the commutator
of $s_i$ with a lift of any element in this group has trivial image
there. After removing the two perfect factors its order divides a
product of a power of $2$ and $13$, while the quotient has exponent
three. On the other hand, Kummer duality makes
it act by inversion there, proving the claim. In particular
$A_i\to M^\times/M^{\times3}$ is injective. Its images for $i=1,2$
are independent since $s_1$ acts by opposite signs on them.

\emph{Frobenius and density.}
Choose any determinant-one matrix of trace zero on factor zero
and the identity on the other two factors and on $M_0$.
This automorphism fixes $L_1,L_2$ pointwise. In
$M(\sqrt[3]{A_1+A_2})$ we can prescribe its lift to fix all cube
roots from $D_1,D_2$ and act nontrivially on the two cube roots
attached to $a_1,a_2$. Indeed the possible actions form a torsor
under the full Kummer dual of $A_1\oplus A_2$. There are four
admissible lifts among $3^{r+2}$. The trace-zero matrices form a
class of $182$ elements in $G$, since their eigenvalues are
$5,-5$ and the diagonal centralizer has order $12$.
Also $[M:\mathbb Q]\le 8\cdot12\cdot2184^3$ by the common
determinant and $|G|=2184$. In a Galois closure over $\mathbb Q$
take all extensions of the indicated lifts and their conjugates.
Chebotarev yields the claimed lower bound, since passing to the
closure preserves the proportion before adjoining the conjugates.

At a prime giving one of the selected lifts the trace criterion
excludes $E_0$, as $0\not\equiv(1+1)^2\pmod{13}$. For each
$i=1,2$ the prime of $L_i$ induced by this choice has residue
degree one, and the local class of $a_i$ is nonzero while those
of $D_i$ vanish. The cusp argument of
Theorem~\ref{thm:positive-cusp} excludes both branches. Removing
the finitely many exceptional primes does not change the density.
\end{proof}

\section{Cyclotomic squares at split primes and composite indices}
\label{sec:splitcyclo}

Write $S_n(A,B)=\sum_{i=0}^{n-1}A^{n-1-i}B^i$ and $S_n(x)=S_n(x,1)$.
The rational-point problem in Paper VIII concerns $D_r\colon r y^2=S_r(x)$
for an odd prime $r$. We remove the requirement that $2$ be inert in the
real cyclotomic field. A second calculation modulo eight resolves the single
case where the comparison modulo four has a one-dimensional kernel.

\begin{theorem}\label{thm:splitlist}
Let $\mathcal R$ consist of the primes $7\le r<1024$ with $r\equiv3\bmod4$,
excluding
\[
 163,\ 491,\ 547,\ 607,\ 827 .
\]
For all $82$ primes in $\mathcal R$ one has
$D_r(\mathbb Q)=\{(1,1),(1,-1)\}$. The same conclusion holds for
$n y^2=S_n(x)$ whenever $n>1$ is odd and the largest prime occurring
to an odd exponent in $n$ belongs to $\mathcal R$.
\end{theorem}

Of the $87$ prime indices in the interval, the uniform test proves
$81$. An additional calculation of square classes modulo eight
settles $31$, giving $82$ in total. The first statement adds the
following $30$ indices to the $52$ treated in Paper VIII.
\[
\begin{gathered}
31,\ 43,\ 127,\ 151,\ 223,\ 239,\ 251,\ 283,\ 307,\ 311,\\
331,\ 431,\ 439,\ 463,\ 499,\ 571,\ 631,\ 643,\ 659,\ 683,\\
691,\ 727,\ 739,\ 751,\ 811,\ 883,\ 911,\ 919,\ 967,\ 971.
\end{gathered}
\]
Neither assertion uses a spectral height comparison. The five omissions
are failures of the circular-unit test. They carry no implication about the
existence of additional rational points.

\subsection{Global data and the local quotient}

Put $r=4g+3$, $d=2g+1$, $\zeta=\exp(2\pi i/r)$,
$\theta_i=-1/(2-\zeta^i-\zeta^{-i})$ for $1\le i\le d$, and $\theta=\theta_1$.
Set
\[
 f(T)=\prod_i(T-\theta_i)=\sum_{j=0}^d
 \frac{\binom{r-j}{j}}{r-j}T^j,\quad
 F=f\bmod2,\qquad \Delta=(f(T)^2-f(T^2))/2\bmod 2.
\]
Here $f$ is integral at $2$, monic and irreducible over $\mathbb Q$.
For $x\ne1$ the point $(U,V)=(x/(x-1)^2,y/(x-1)^d)$ lies on
$C\colon V^2=f(U)$, by pairing inverse roots in $S_r$. Use the odd-degree
model with point $\infty$, its Jacobian $J$ and $\iota(P)=[P-\infty]$.
Write $K=\mathbb Q(\theta)$ and factor the separable polynomial
$F=\prod_{\nu=1}^t F_\nu$ over $\mathbb F_2$. Its roots are distinct since
the reductions of the powers of $\zeta$ have order $r$ and equal traces
identify inverse pairs. Thus $K\otimes\mathbb Q_2$ is a product of unramified
fields, with residue algebra $k=\mathbb F_2[Z]/(F)$.

We recall the odd-degree descent of Paper VIII, Section~2, following \cite{Sch}. Over either
$L=\mathbb Q$ or $\mathbb Q_2$ the Kummer map $\delta$ injects $J(L)/2J(L)$
into the square classes of $(K\otimes L)^\times$. It sends $\iota(U,V)$
to $U-\theta$ when $V\ne0$, and traces to norms. Each local image has
a unit representative in \emph{every} factor. Indeed, over a field containing
the point, adjoining the roots at $2$ is unramified. If $U$ is integral,
at most one factor $U-\theta_i$ has positive valuation and its valuation
is even by $f(U)=V^2$. Otherwise all valuations agree and $d$ is odd.
Norms preserve even valuations, and moving divisors off the branch locus
gives the claim. At every prime away from $r$ the differences between distinct
roots are units. Indeed the factors of
$(\zeta^i+\zeta^{-i})-(\zeta^j+\zeta^{-j})$ are roots of unity
and factors of the form $1-\zeta^a$ with $a\not\equiv0\bmod r$.
Thus the same argument applies away from $r$ globally.
At $r$ the real cyclotomic field has one prime, of residue degree
one. The norm of the Kummer image is a square, so its valuation
at this last prime is also even.

Let $S\subset\mathbb F_2^d$ be generated by the $g$ sign vectors with
a final block of $2j$ negative signs, $1\le j\le g$. This contains the
signatures of the global images since the $\theta_i$ are increasing and
complex pairs contribute positive norms. For $1\le l<d$ let
$e_l=1+\sum_{i=1}^l(\zeta^i+\zeta^{-i})$ and change its sign if necessary
to obtain $e_l^+$ of positive norm. Before the sign change the bits are
$\lfloor(2l+1)i/r\rfloor\bmod2$ by the sine quotient. For a local unit $z$ put
\[
 D(z)=(z^2-\sigma z)/2\bmod2,\qquad \lambda(z)=D(z)/\bar z^2,
\]
where $\sigma$ is componentwise arithmetic Frobenius. This character
$\lambda$ is additive on products and kills squares. Write
$\kappa=\lambda\delta$.

\begin{lemma}\label{lem:jointunits}
Let $A$ be the matrix of sign bits of the $e_l^+$ and $B$ the matrix
of their $\lambda$ values. If the vertically stacked matrix
$\binom{A}{B}$ has rank $d-1$, then $K$ has odd class number and every
global Kummer class has a representative $\prod_l(e_l^+)^{c_l}$
with $Ac\in S$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:jointunits}]
The joint map kills squares. Hence the $d-1$ positive-norm units are
independent modulo squares of the full unit group $E$. The unit $-1$ gives an
additional independent class by its negative norm. Dirichlet's unit theorem
gives $\dim_{\mathbb F_2}E/E^2=d$. Thus the circular units $C_0$ satisfy
$C_0 E^2=E$, making $[E:C_0]$ odd. For prime conductor this index is the
class number of $K$ by the circular-unit index theorem
\cite[Theorem~8.2]{Wash}. See also \cite[Proposition~1]{Dum}.
Here $e_l=\zeta^{-l}(1-\zeta^{2l+1})/(1-\zeta)$, so our generators
belong to that circular-unit group. An element with even
finite valuations therefore generates the square of a principal fractional
ideal. Its unit representative has positive norm by descent, so the
independent class of $-1$ is absent. Its real signature belongs to $S$.
\end{proof}

Let $N$ be a basis matrix for $\{c:Ac\in S\}$ and $W=BN$.
\begin{lemma}[Global and local dimensions]\label{lem:localdim}
Assume the joint rank in Lemma~\ref{lem:jointunits} and that
$W$ has exactly $g$ columns of rank $g$. Then
\[
 \kappa(J(\mathbb Q))\subseteq\operatorname{im}W,\qquad
 P\in J(\mathbb Q),\quad \kappa(P)=0\ \Longrightarrow\ P\in 2J(\mathbb Q).
 \tag{S1}
\]
\[
 \dim_{\mathbb F_2} J(\mathbb Q_2)/2J(\mathbb Q_2)=g+t-1 .
 \tag{S2}
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:localdim}]
By Lemma~\ref{lem:jointunits} a rational image has unit exponents
$Nc$ and $\kappa$-value $Wc$. If $Wc=0$ then $c=0$, and
injectivity of $\delta$ proves (S1).
For (S2) the local $2$-torsion is the space of even subsets
of the $d$ finite roots invariant under Frobenius. The $t$ orbit
bits satisfy one parity equation, nontrivial since $d$ is odd.
Hence $\#J(\mathbb Q_2)[2]=2^{t-1}$. An open subgroup
$U\simeq\mathbb Z_2^g$ has $[U:2U]=2^g$. Writing
$G=J(\mathbb Q_2)$, multiplication by two gives
$[2G:2U]=[G:U]/\#G[2]$ since $U$ is torsion free.
Taking the quotient of $[G:2U]$ by $[2G:2U]$ proves (S2).
\end{proof}

\subsection{Two kinds of local classes}

Let $L$ now denote the abelian logarithm in the basis
$\omega_j=U^j\,dU/(2V)$, $0\le j<g$. Choose a monic irreducible
$H\in\mathbb F_2[T]$ of degree $e$, coprime to $FF'$. In
$k_H=\mathbb F_2[T]/H$ put $a=T\bmod H$, $b=\sqrt{F(a)}$.
Lift $b$ to $v$ in the unramified extension of degree $e$ and solve
$f(u)=v^2$ with $\bar u=a$ by Hensel's lemma.
\begin{lemma}[Trace classes]\label{lem:traceclasses}
For $E_H=\operatorname{Tr}\iota(u,v)$ set $X_H=\kappa(E_H)$ and
$Y_H=L(E_H)\bmod2$. With $M_H$ the polynomial of degree $<e$ taking
the value $\sqrt{\Delta(a)}H'(a)/F'(a)$ at $a$, we have
\[
 X_H=\left(\frac{M_H(Z)}{H(Z)}\right)^2+\frac{ZH'(Z)}{H(Z)},\qquad
 Y_{H,j}=\operatorname{Tr}_{k_H/\mathbb F_2}\frac{b a^j}{F'(a)} .
 \tag{S3}
\]
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:traceclasses}]
These are the trace formulas of Paper VIII evaluated in the product $k$.
Indeed $D(z)=(z^2-\sigma z)/2\bmod2$ satisfies
$D(\theta)=0$ since $\sigma\theta=\theta^2/(1+4\theta)$.
Expansion of $D(f(u))=0$ yields $D(u)=\Delta(a)/F'(a)^2$. Consequently
$\lambda(u-\theta)=D(u)/(a+Z)^2+Z/(a+Z)$ in a common residue extension.
Summation over the conjugates of $a$, keeping $Z$ fixed, gives (S3)
by partial fractions. For the logarithm use the smooth parameter $V$.
Integration on the disc is valid by the extension of the Abel map to the
N\'eron model on the smooth locus \cite[Ch.~1]{BLR}. More explicitly, translate the
image of the initial section to zero. The completed disc then maps
to the formal group by integral series with zero constant term.
An invariant differential pulls back to the corresponding $\omega_j$.
After a fixed scaling to clear denominators, integration in degree
$n$ costs at most $v_2(n+1)$ in valuation. Hence the primitive
converges on this disc of parameter differences in $2\mathcal O$.
It agrees with the logarithm near zero, and therefore on the whole
disc by the formal group identity.
The form $\omega_j=U(V)^j\,dV/f'(U(V))$ has integral coefficients
and even linear coefficient at either lift $\pm v$, since $U(V)$ is an
integral series in $V^2-v^2$. The classes of $(u,v)$ and $(u,-v)$
are opposite in the Jacobian. Consequently the logarithm of
$\iota(u,v)$ is half the integral from $-v$ to $v$. In the
expansion about $-v$, the constant term contributes
$v u^j/f'(u)$ after division by two. The linear term vanishes
modulo two by the even coefficient, and a term of degree $n\ge2$
has valuation at least $n-v_2(n+1)\ge1$. Taking the unramified
trace gives the claimed integral logarithm and reduction.
\end{proof}

\begin{lemma}\label{lem:extraclasses}
For $c\in k_H$ lift $v'=v+2\widehat c$ and solve $f(u')=v'^2$ in
the same disc. Put $E_{H,c}=\operatorname{Tr}(\iota(u',v')-\iota(u,v))$.
Then $\kappa(E_{H,c})=0$, and
\[
 L_j(E_{H,c})/2\bmod2=\operatorname{Tr}_{k_H/\mathbb F_2}
                      \frac{ca^j}{F'(a)}.
 \tag{S4}
\]
Their Kummer images admit representatives $1+4w$. The bits
$B_\nu=\operatorname{Tr}_{\mathbb F_2[T]/F_\nu\,/\,\mathbb F_2}(\bar w_\nu)$
are
\[
 B_\nu(H,c)=\operatorname{Tr}_{k_H/\mathbb F_2}
 \left(\frac{c^2+bc}{F'(a)}\frac{F_\nu'(a)}{F_\nu(a)}\right).
 \tag{S5}
\]
As $H,c$ vary these vectors span the even-weight subspace of
$\mathbb F_2^t$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:extraclasses}]
Integration from $v$ to $v'$ uses the same estimates as (S3), giving
(S4). Taylor expansion gives $(u'-u)/4\bmod2=(c^2+bc)/F'(a)$.
Take the norm of $1+(u'-u)/(u-\theta)$ modulo eight. Summing over
the conjugates of $a$ and then over the roots of $F_\nu$ gives (S5)
since $\sum_{F_\nu(z)=0}1/(a+z)=F_\nu'(a)/F_\nu(a)$.
The bits are additive and invariant under a square change between
representatives congruent to $1\bmod4$. Indeed $(1+2s)^2=1+4(s+s^2)$,
and a square root of a unit reducing to $1$ also reduces to $1$.

For a vector orthogonal to all columns (S5), put
$P=\prod_{\nu\text{ in its support}} F_\nu$ and $A=P'/(P F')$.
For every admissible $a$ the trace pairing gives
$\sqrt{A(a)}=b A(a)$, because
$\operatorname{Tr}(c^2 A)=\operatorname{Tr}(c\sqrt A)$ for every $c$.
Thus $A(1+FA)=0$ as a rational function, by infinitely many
specializations. This gives $P'=0$ or $(F/P)'=0$. Separability implies
$P=1$ or $P=F$. Both choices give orthogonality, proving the assertion.
\end{proof}

\begin{proposition}\label{prop:splitcrit}
Assume the joint unit and $W$ ranks above. Choose $g$ columns (S3)
forming matrices $X,Y$ with $\operatorname{rank}X=g$. Set
\[
 \mathcal M=\begin{pmatrix} W&X\\0&Y\end{pmatrix},
 \qquad e_*=(0,\ldots,0,1)^{\mathsf T}\in\mathbb F_2^g .
\]
It suffices for $D_r(\mathbb Q)=\{(1,\pm1)\}$ that
\[
 \operatorname{rank}\mathcal M=2g,\qquad
 (0,e_*)\notin\operatorname{im}\mathcal M,\qquad
 1+Z^{-2}\notin\operatorname{im}W .
 \tag{S6}
\]
In particular no full-rank condition on $Y$ is needed.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:splitcrit}]
The $g$ classes chosen in (S3) and $t-1$ classes with independent bits
in (S5) form a basis modulo twice the local group. Apply $\kappa$ to
any relation, then the bits, and use (S2). The logarithm is integral on
the entire group: repeatedly subtract a sum of the basis representatives
and divide by two. The logarithms of the remainders multiplied by $2^m$
tend uniformly to zero by compactness. Thus the local pair
$(\kappa,L\bmod2)$ is always $(Xc,Yc)$ for some binary vector $c$.
If a rational class has even logarithm, $Xc=Wb$ by (S1) and $Yc=0$.
Full rank of $\mathcal M$ forces $c=0$, hence the class is twice a
rational class. For a nonzero logarithm we may therefore divide by two
globally until its reduction is nonzero. The resulting direction $v$
must satisfy $(0,v)\in\operatorname{im}\mathcal M$. This last
claim follows by writing $Xc=Wb$ and $v=Yc$, so the input
$(b,c)$ has image $(0,v)$ in characteristic two. Division terminates
after the minimum of the valuations of the nonzero logarithm
coordinates, by integrality at every stage.

For completeness, take $x\ne1$. We have $x\ne0$, and reciprocity
allows $v_2(x)\ge0$. If $x$ is even, then $1+x\equiv ry^2\bmod4$
forces $x\equiv2\bmod4$, whence $U\equiv2\bmod4$ and
$\kappa(\iota(U,V))=1+Z^{-2}$. If $x$ is odd, the point is near
$\infty$ with parameter $s=U^g/V$, $v_2(s)=v_2(x-1)>0$.
Writing $w=1/U$ gives $w=s^2 w^d f(1/w)$, so $w=s^2(1+O(s^2))$
with integral coefficients. The forms
$-(s/2) w^{g-j-2}\,dw$ expand in even powers of $s$ with integral
coefficients. Their primitives have odd denominators. The last is
$-s+O(s^3)$ and the earlier ones belong to $s^3\mathbb Z_2$.
Thus the normalized logarithm is nonzero with direction $e_*$.
Both cases contradict (S6).
\end{proof}

\subsection{The extra comparison at index 31}

\begin{lemma}[The exceptional index]\label{lem:exception31}
For $r=31$, every $P\in J(\mathbb Q)\setminus2J(\mathbb Q)$
has $L(P)\in2\mathbb Z_2^7$ and its half logarithm reduces to a
coset of $\operatorname{im}Y$ containing neither $0$ nor $e_*$.
In particular $D_{31}(\mathbb Q)=\{(1,\pm1)\}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:exception31}]
Binary polynomials and vectors are encoded with the constant or first
coordinate in the least significant bit. Here $g=7$, $F=32907$,
$(F_1,F_2,F_3)=(37,41,47)$. In the order of (S3), the data are
\[
\begin{array}{c|rrrrrrr}
H&2&11&13&25&31&55&61\\ \hline
X_H&24678&27504&12494&24552&24014&15070&9608\\
Y_H&1&39&57&94&74&95&121\\
W_j&16660&5674&21358&4&21764&5690&18046
\end{array}
\]
The $W_j$ are ordered by increasing $j$, independently of $H$.
The ranks of $W,X,Y,[W\ X]$ are $7,7,5,13$, respectively.
The intersection $\operatorname{im}W\cap\operatorname{im}X$ is generated
by $1360=W_2+W_5+W_7$, and $1+Z^{-2}\notin\operatorname{im}W$.
The full-rank test on $\mathcal M$ fails here.

Let $P\in J(\mathbb Q)\setminus2J(\mathbb Q)$. By (S1) its
$\kappa$-image is nonzero and belongs to $\operatorname{im}W$.
The local basis argument of Proposition~\ref{prop:splitcrit}
places it in $\operatorname{im}X$. Thus $\kappa(P)=1360$,
whose unique global unit class is represented by
$u_0=\prod_{l\in\{1,2,5,6,7,8,9,11\}}e_l^+$.
Factor $f=A C$ over $\mathbb Z_2$ with $A\bmod2=F_2$, where $F_2$ is
the middle factor encoded by $41$. Let $T_0$ be the sum of the
Weierstrass classes for roots of $A$. This local $2$-torsion class has
Kummer coordinates $-A(\theta)$ on the other factors and $C(\theta)$
on the middle factor. Indeed the product over the five roots of $A$
gives the first formula. On the middle factor use instead the ten
complementary roots, since the total divisor class is zero. Evaluation
away from a given root follows by continuity of its Kummer coordinate.

For verification, the coefficient lists in ascending order modulo eight are
\[
\begin{aligned}
 u_0&=(5,2,3,3,3,2,7,1,1,1,1,2,2,4,5),\\
 A&=(7,0,0,5,6,1),\qquad C=(1,7,2,0,7,3,7,0,3,2,1).
\end{aligned}
\]
In the first line the variable is $\theta$. For each lifted factor let
$q_\nu=u_0\delta(T_0)_\nu$ using the representatives just given.
Let $s_\nu$ be the binary lift of $\sqrt{\bar q_\nu}$.
All $q_\nu-s_\nu^2$ vanish modulo four. The table records
$w_\nu=(q_\nu-s_\nu^2)/(4s_\nu^2)\bmod2$, using coefficient lists for
$q_\nu$ and binary codes for the next two columns.
\[
\begin{array}{c|c|r|r|r}
 F_\nu&q_\nu\bmod8&s_\nu&w_\nu&\operatorname{Tr}w_\nu\\\hline
 37&(1,4,2,4,5)&5&18&0\\
 41&(5,6,3,2,5)&7&5&1\\
 47&(5,5,7,6,4)&28&5&1
\end{array}
\]
Thus $\kappa(P-T_0)=0$ and its bits have code $6$. For $H=11$
the choices $c=1,a$ in (S4)--(S5) yield respectively
$(B,L/2\bmod2)=(3,105),(5,116)$. These two independent bit
vectors complete the local basis. Their sum has code $6$, so
$P-T_0=E_{H,1}+E_{H,a}+2R$ for some $R\in J(\mathbb Q_2)$.
The basis argument gives $L(R)\bmod2\in\operatorname{im}Y$.
Since $L(T_0)=0$, this proves evenness of $L(P)$ and gives
\[
 L(P)/2\bmod2\ \in\ 29+\operatorname{im}Y,\qquad 29=105\mathbin{\mathrm{xor}}116.
\]
Here $\operatorname{rank}[Y\ 29]=6$ while
$\operatorname{rank}[Y\ 64]=5$. In particular the coset contains
neither $0$ nor $e_*=64$. Any rational class with nonzero logarithm
is a power of two times an indivisible class, since local logarithms
are integral. At each division the minimum finite valuation drops by one.
For an indivisible class the coset calculation shows that this
minimum is exactly one, since $L(P)$ is even and $L(P)/2$ is
nonzero modulo two. Hence its direction cannot equal $e_*$.
The local expansions at the end of Proposition~\ref{prop:splitcrit}
now exclude odd $x\ne1$ and, by $1+Z^{-2}\notin\operatorname{im}W$,
even $x$ after reciprocation.
\end{proof}

\subsection{Exhaustion and the passage to odd indices}

\begin{proposition}[Finite rank calculation]\label{prop:ranktable}
For the $81$ indices in $\mathcal R\setminus\{31\}$,
the hypotheses of Proposition~\ref{prop:splitcrit} hold.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:ranktable}]
The exact binary calculation in \texttt{finite.py} runs over all $87$
primes in the stated progression and interval. Frobenius orbit lengths
are the least $k>0$ with $2^k\equiv\pm1\bmod r$. The factorization uses
gcds with traces of powers of $Z$ and checks the number and degrees
of factors. The sign reduction carries the $\lambda$ values along
with the signatures, using $D(\zeta^i+\zeta^{-i})=1$ and the addition
law $D(u+v)=D(u)+D(v)+\bar u\bar v$. Where the signature rank alone
is deficient, use the joint rank and reduce the sign columns modulo
$S$, keeping the $\lambda$ values of a basis of dependencies. This gives
eight additional indices:
\[
\begin{array}{c|rrrrrrrr}
r&239&311&463&659&683&751&883&967\\\hline
d-1-\operatorname{rank} A&3&10&3&3&5&4&6&3\\
t&1&1&1&1&31&1&1&1
\end{array}
\]
In each column $\operatorname{rank}\binom{A}{B}=d-1$ and $W$ has
dimension $g$. For (S3) and (S5) enumerate monic
irreducibles through degree $15$ in increasing binary order, skipping
divisors of $FF'$. Retain independent $X$ columns and, separately,
independent bit vectors for $c$ ranging over the power basis. The
field trace of $z$ is the coefficient of $T^{e-1}$ in $zH'\bmod H$,
by interpolation. Append each direction in (S6) to its matrix to test
nonmembership. These operations yield the following disjoint counts.
\[
\begin{array}{lr}
\text{Insufficient joint unit rank}&5\\
\text{All tests (S6), one residue field}&59\\
\text{All tests (S6), several residue fields}&22\\
\text{Separate comparison modulo eight at }31&1
\end{array}
\]
A numerical entry in \texttt{finite.csv} records
$2g-\operatorname{rank}[W\ X]$, an upper bound for the rational
rank by (S1) and the absence of rational $2$-torsion.
The file records $31$ as a failure of the uniform criterion.
The separate script \texttt{check31.py} Hensel-lifts the factors modulo
eight, constructs $u_0$ using $\zeta+\zeta^{-1}=2+1/\theta$, and checks
the two extra columns and all ranks used at $31$. These finite checks
restrict the full rational group, with no height cutoff.
\end{proof}

\begin{corollary}\label{cor:oddcomposite}
Let $n>1$ be odd. Suppose $r\in\mathcal R$ occurs to odd exponent in $n$
and no prime $\ell\equiv1\bmod r$ occurs to odd exponent in $n$.
Then $n y^2=S_n(x)$ has only $(1,\pm1)$ over $\mathbb Q$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:oddcomposite}]
Write $x=A/B$ in lowest terms with $B>0$, and assume $x\ne1$.
Since $n-1$ is even, $S_n(A,B)/n$ is a rational square.
Thus $r\mid S_n(A,B)$ and $r\mid A^n-B^n$. Put $m=n/r$,
$U=A^m$, $V=B^m$. Frobenius modulo $r$ gives $U\equiv V\bmod r$.
These are distinct coprime integers since $m$ is odd.
In $S_n(A,B)=S_m(A,B)S_r(U,V)$ the second factor has $r$-adic
valuation one by the binomial expansion. Any other prime $\ell$ in
it has $\operatorname{ord}_\ell(U/V)=r$, hence $\ell\equiv1\bmod r$.
It cannot divide $S_m(A,B)$, which divides $U-V$. Therefore its
valuation is even. Positivity gives $S_r(U,V)/r$ a square, contradicting
the prime case at $U/V$, proved by Propositions~\ref{prop:ranktable}
and~\ref{prop:splitcrit} and Lemma~\ref{lem:exception31}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:splitlist}]
The three cited results prove the first assertion. For the second,
take $r$ largest among the primes occurring to odd exponent in $n$.
Any prime $\ell\equiv1\bmod r$ is strictly larger than $r$,
so has even exponent in $n$. Corollary~\ref{cor:oddcomposite}
applies.
\end{proof}

For instance this covers $n=31s^2$ for every positive odd $s$, and
$n=93$. These are statements about the normalized geometric sum.
They do not classify the different equation $x^2+y^3=z^{93}$.

\section{Odd multiplicities at exact orders and deletion of large ranks}
\label{sec:oddorders}

The result on $D_r$ gives a parity conclusion in Paper III that needs no
height estimate. For Paper VII we obtain an asymptotic deletion threshold
and an unconditional exclusion of all perfect powers for a family of bases.
The primes of odd multiplicity below may have multiplicity greater than two.

\subsection{The primitive part of a cyclotomic factor}

For an integer $q$ with $|q|\ge2$ and a prime $r\ge7$ put
\[
 j=2^i r^b,\qquad i\ge0,\quad b\ge1,\qquad
 z=\begin{cases}
 q^{r^{b-1}}&i=0,\\
 -q^{2^{i-1}r^{b-1}}&i\ge1 .
 \end{cases}
\]
Write $\Phi_j$ for the cyclotomic polynomial and let $\mathcal R$ be the
set of $82$ primes in Theorem~\ref{thm:splitlist}. Put
$\epsilon=1$ if $r\mid z-1$ and $\epsilon=0$ otherwise.

\begin{proposition}\label{prop:exactodd}
The integer
\[
 P_j(q)=\frac{\Phi_j(q)}{r^\epsilon}
       =\frac{S_r(z)}{r^\epsilon}
\]
consists precisely of the primes of order $j$ in $q^j-1$, with their
full multiplicities. If $\epsilon=0$ or $r\in\mathcal R$, at least one
of them has odd multiplicity. Moreover, if $\epsilon=0$ and $P_j(q)$ is
an $e$th power for an integer $e\ge2$, then $e$ is odd and $e\mid p-1$
for some prime $p\mid q$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:exactodd}]
The factorization formula follows from
$\Phi_{r^b}(T)=S_r(T^{r^{b-1}})$ and
$\Phi_{2^i r^b}(T)=\Phi_{r^b}(-T^{2^{i-1}})$ for $i\ge1$.
Reduction modulo $r$ followed by the binomial expansion gives
$v_r(S_r(z))=\epsilon$. Every other prime $\ell$ of $S_r(z)$ is odd
and $\operatorname{ord}_\ell(z)=r$. For $i=0$ this forces
$\operatorname{ord}_\ell(q)=r^b$. For $i\ge1$, the order of $-z$
is $2r$, so the order of $q$ is $2^i r^b$ by the formula for the order
of a power. Conversely a prime of order $j$ divides no cyclotomic
factor at a proper divisor of $j$. Thus its entire valuation occurs here.

For $\epsilon=1$ and $r\in\mathcal R$, a square would give a rational
point on $D_r$ at $x=z\ne1$. For $\epsilon=0$, $S_r(z)>1$ and the
four exceptional signed solutions in the Nagell--Ljunggren
criterion of Bennett and Levin have indices $5,4,3,3$.
Their Proposition~1~\cite{BL} gives the two restrictions on $e$,
since $z$ and $q$ have the same prime support. This also rules out squares.
\end{proof}

The central case $\epsilon=1$ extends to coprime integers $A>|B|>0$.
Replace $q$ by $A/B$, interpret the congruence only for $r\nmid AB$,
and homogenize $\Phi_j$. Clearing the denominator in $S_r(z)$ multiplies
by an $(r-1)$st power, a square. The order calculation is unchanged.
For instance $A\equiv B\bmod31$ gives a distinct prime of odd multiplicity
and exact order $31^b$ for every $b\ge1$. Thus in this branch
$S_{31^b}(A,B)=cY^2$ is impossible even when $c$ is supported on
arbitrary primes of earlier terms $A^s-B^s$, $1\le s<31^b$.

\subsection{A criterion for each rank in a flag}

For a composition $\mathbf d=(d_1,\ldots,d_s)$ of $d$, write
$m=\max d_a$ and
\[
 c_h=\lfloor d/h\rfloor-\sum_a\lfloor d_a/h\rfloor,\qquad
 F=\prod_{h=2}^d|\Phi_h(q)|^{c_h}.
\]
This is the absolute Gaussian multinomial of Paper VII.
The rank of $\ell\nmid q$ is the least $h$ for which
$\ell\mid(q^h-1)/(q-1)$. Write $F_{>K}$ for the result of deleting
all prime powers of rank at most $K$.

\begin{lemma}\label{lem:flagvaluation}
For every prime $\ell$ of order $j$ as in Proposition~\ref{prop:exactodd},
its rank is $j$ and
\[
 v_\ell(F)=c_j v_\ell(q^j-1)+\sum_{a\ge1} c_{j\ell^a}.
\]
In particular if $j>K$, $j(j+1)>d$ and $c_j$ is odd, the parity
obstruction survives in $F_{>K}$ whenever the proposition applies.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:flagvaluation}]
For $j\mid h$, lifting the exponent gives
$v_\ell(q^h-1)=v_\ell(q^j-1)+v_\ell(h/j)$, and otherwise it gives zero.
Summation in the numerator and denominator factorials gives the displayed
formula. Since $\ell\equiv1\bmod j$, the sum vanishes for $j(j+1)>d$.
\end{proof}

For $d=31$ and every nontrivial composition, the cutoff $K=30$ still
leaves a nonsquare at every signed integral base. Indeed $c_{31}=1$.
This includes the projective case and allows arbitrary changes to all
lower ranks.

\begin{theorem}\label{thm:manyflag}
Fix $1/2\le\alpha<1$ and $m\le\alpha d$. Let $N$ count the distinct
primes occurring to odd multiplicity in $F_{>\lfloor\alpha d\rfloor}$.
Uniformly in the composition and the signed integer base,
\[
 \liminf_{d\to\infty}\frac{N\log d}{d}\ \ge\ \frac{1-\alpha}{3}.
\]
Along every sequence with $\log |q|=o(d)$ the right-hand side can be
replaced by $2(1-\alpha)$. For all sufficiently large $d$ depending
only on $\alpha$, any exponent $e\ge2$ for which this retained integer
is an $e$th power must be odd and divide $p-1$ for some prime $p\mid q$.
Consequently all perfect powers are excluded if each such $p-1$ is a
power of two, including $1$. This covers, for example, all powers of
$2,3,5,17,257$ and $65537$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:manyflag}]
Use $j=2^i r$ in $(\alpha d,d]$, so $c_j=1$ and each prime of order
$j$ keeps its full multiplicity for large $d$. Distinct $j$ give disjoint
prime sets. For fixed $i\ge2$ exclude $r\equiv1\bmod 2^i$.
The remaining primes have $\epsilon=0$ for every $q$, since
$q^{2^{i-1}}\equiv-1\bmod r$ would require order $2^i$.
The prime number theorem in arithmetic progressions for the fixed
modulus $2^i$ gives
\[
 \left((1-\alpha)2^{-i}(1-2^{1-i})+o(1)\right)\frac{d}{\log d}
\]
eligible indices. Sum first over $2\le i\le I$, then let $I$ tend to
infinity. The geometric series sums to $1/3$. Already $i=2$ supplies
a full factor $P_j(q)>1$ coprime to its cofactor, so the exponent
restriction follows from Proposition~\ref{prop:exactodd}.

If $\log|q|=o(d)$, use all fixed $i\ge0$, omitting only primes
$r\mid q-1$ for $i=0$ or $r\mid q^{2^{i-1}}+1$ for $i\ge1$.
In the relevant interval their number is $O_i(\log|q|/\log d)$
because their product divides the indicated nonzero integer.
For each fixed $i$ this costs $o(d/\log d)$. The ordinary prime
number theorem and $\sum_{i\ge0}2^{-i}=2$ give the claim by the
same finite truncation. This argument uses no uniformity in a
growing modulus.
\end{proof}

\subsection{Uniform improvement using reciprocity}
\begin{corollary}\label{cor:constants}
For the same flags and signed integer bases as
Theorem~\ref{thm:manyflag}, without a growth condition on $q$,
\[
 \liminf_{d\to\infty}\frac{N\log d}{d}
 \ge (1-\alpha)
 \begin{cases}
 2 & q\text{ even or }q\equiv1\pmod4,\\
 7/4 & q\equiv3\pmod8,\\
 3/2 & \text{in general}.
 \end{cases}
\]
Each restricted assertion applies along arbitrary sequences satisfying
the indicated condition. The bound does not use the list of $82$ curves.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:constants}]
For $j=r$ prime in the top interval, if $r\nmid q-1$ use
Proposition~\ref{prop:exactodd} with $\epsilon=0$. If $r\mid q-1$,
use the prime $r$ itself, as in the revised version of~\cite{VII}.
Its rank is $r$ since $(q^h-1)/(q-1)\equiv h\bmod r$.
Lifting the exponent gives valuation $v_r(h)$ on this quotient.
As $r>d/2$ and all parts are less than $r$, its order in $F$ is
exactly one. This contributes the constant one after extraction
of the factor $1-\alpha$.

For fixed $i\ge1$ consider $j=2^i r$ and put $z=-q^{2^{i-1}}$.
Outside the central case the earlier proof applies. In the central
case a square of the exact-order part would give
$r y^2=\Phi_r(z)$. By the two congruences for rational points
in the revised Article~VIII~\cite{VIII}, this requires
$z\in1+4\mathbb Z_2$ and even $z\in1+8\mathbb Z_2$
if $r\equiv3\pmod4$. For $i\ge2$ the first condition is
impossible since $z$ is even or $-1$ modulo four. These indices contribute
$\sum_{i\ge2}2^{-i}=1/2$ by fixed truncation and passage to the
limit. At $i=1$ all ranks count if $q$ is even or $1$ modulo four,
giving another $1/2$. For $q\equiv3\pmod8$ at least the primes
$r\equiv3\pmod4$ count, giving $1/4$ by the prime number theorem
in progressions. In each case the ranks lie strictly above the cutoff,
and a prime cannot have two ranks. This proves the claim.
\end{proof}

\section{Code and reproducibility}\label{sec:code}
The computational supplement~\cite{Code}, Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981},
contains a directory \path{X/} for this article. The following paths
are relative to the root of the deposit. Use Python~3 with assertions
enabled. Run each script in its own directory. The modular-symbol
calculation requires SymPy, and the optional accelerator comparison
uses NumPy and a CUDA-compatible CuPy installation. The small-radical bounds, uniform remainders, optimizing steps and
uniform flag bound require no scripts.

\subsubsection*{Quartic sieve, Section~\ref{sec:luca-near}}
\path{X/fermat/more/dhr10.py} encloses the two integrals by rational
arithmetic, checks the $1250$ subintervals at the upper transition and
proves the final strict inequalities for ten factors. For comparison
\path{X/fermat/more/dhr.py} verifies the weaker bound of eleven with
$b=.41$ and weight constant $4.6$. Its upper estimate freezes the
sieve function at $4.25$. Neither calculation checks a list of
candidate primes $q$.

\subsubsection*{Conductor and heights, Section~\ref{sec:cond}}
\path{X/conductor/verify.py} reads \path{census7.json}, recomputes
the invariants and reconstructs the eight pairs. Compare
\path{result.txt}. This default check validates retained rows only.
To repeat the entire scan supply \path{--local} followed by the
directory containing Cremona's first fifty \path{allcurves} files,
or use \path{--full} to download them from~\cite{Cr}. Both options
verify the Git blob identifiers before scanning. The script
\path{X/conductor/constants.py} checks the rational inequalities,
circle tests and logarithmic estimates for Theorem~\ref{thm:17}.
The hypotheses on heights and the completeness of the enumeration
remain external.

\subsubsection*{Level comparison, Section~\ref{sec:freylevel} and Appendix~\ref{sec:check864}}
To check the compatibility of the seven reference curves, run
\path{X/frey/trace_levels.py} and compare the output with
\path{trace_levels.txt}. This optional legacy check enumerates the $48$ vectors and tests
all ten pairs of small levels. The sign argument in the text dispenses
with these enumerations. The calculation in the appendix uses
\path{X/frey/alternative/manin_864.py} for the dimensions and the
Hecke matrices on the relevant eigenspace. The expected matrices are
recorded in \path{manin_864.txt}.

\subsubsection*{Common reference, Proposition~\ref{prop:support}}
\path{X/gpu/support.cpp} and \path{X/gpu/support.py} independently
reconstruct the larger array through $400000$. The latter accepts
an output filename. \path{X/gpu/sieve_support.py} reads the resulting
little-endian binary file as its argument, checks its digest and
generates \path{X/gpu/support.csv}. Columns with prefix
\texttt{pool} give $A_s$, and those with prefix \texttt{common}
give $B_s$. The row numbers start at one. The default check uses
\path{X/gpu/support.bin}. The full CPU and GPU modes recompute it.

\subsubsection*{Large trace table, Section~\ref{sec:freylevel}}
\path{X/gpu/cpu.cpp} computes the seven traces at each prime and
the nine lower bounds $b_m$. Compile using C++17 with optimization
and, optionally, OpenMP. Redirect standard output to a new binary
file and standard error to a new text file. On a little-endian
machine these agree with \path{check.bin} and \path{cpu.txt}.
The binary consists of seven signed $32$-bit entries per prime
in table order, with primes increasing.
\path{X/gpu/traces.py} computes the same array on a GPU using
Euler's criterion. The SHA-256 in \path{transcript.txt} refers to
the little-endian array. Device information and timings may differ.
The CPU implementation suffices for this numerical result.

For Table~\ref{tab:win}, \path{X/gpu/windows.py} uses CUDA and
Euler's criterion. The independent \path{X/gpu/windows.cpp} builds
a prime sieve and evaluates the cubics by finite differences against
a residue table. Compile as for \path{cpu.cpp}, giving the level and
last interval number as arguments. For each row, hash the binary output
and compare the prime, model, trace and digest with
\path{X/gpu/windows.csv}. Model indices in the file start at zero.
Each digest covers signed little-endian 32-bit traces ordered by
increasing prime and then by model across all the tested windows.
The GPU batches 24 primes and partitions each sum into 96 partial
blocks. Cubic evaluation reduces the square modulo the prime before
multiplying by the linear factor. Every prime here is below seven
million, so all products in the kernel fit in signed 64-bit integers.
These two checks concern the table alone.

\subsubsection*{Cubic descent, Section~\ref{sec:fermat-reciprocity}}
\path{X/fermat/cusp_test.py} computes the local slopes, cubic
characters and joint list of $52$ primes in \path{witness_log.txt}.
\path{X/fermat/joint_check.py} imports that module and checks the
three Frobenius witnesses in \path{joint_log.txt}. The unit bases,
disc computations and external ideal relations from~\cite{J}
are inputs to the respective statements. These scripts do not
verify them.

\subsubsection*{Cyclotomic curves, Section~\ref{sec:splitcyclo}}
Run \texttt{python3 finite.py 7 1023} in \path{X/cyclic/} and
compare \path{finite.csv}. The script \path{X/cyclic/finite.py}
certifies $81$ of the $87$ indices by the general criterion.
Then run \path{X/cyclic/check31.py} and compare \path{check31.txt}
for the additional index $31$. Five failures of the joint unit
test remain. The odd composite indices and the flag applications
are deductions from the prime case.

\section{Conclusions}
For primitive progressions the one-term remainder has optimal
power up to an arbitrarily small loss at fixed support. For varying
support the local lower construction leaves a gap in the dependence
on its size. The support-restricted and global multiplicity statements have
different strengths. Eight pairs suffice in the range of the conductor
enumeration. Extending the sharp bound of nine beyond that range remains
open. In the quartic sieve the two factors of the coefficient are
structural. Treating a prime coefficient would require a different
construction. In the cyclotomic descent the remaining five indices
require control of unit classes missed by the joint rank computation.
In the cubic descent it is the kernel on global points that still
needs to be controlled.

\appendix

\section{An independent check of the competing newforms}
\label{sec:check864}

This supplement gives an alternative verification of (U). It uses
the local conductor calculation for the chosen twist $G$, residual
irreducibility and ordinary prime-level lowering. It avoids identifying
the linear inertia group of an irrational newform with $S_3$. In
trivial character and weight two the determinant is cyclotomic,
so inertia at three for $p\ge11$ has determinant one. A faithful
linear copy of $S_3$ in $\mathrm{SL}_2$ in odd characteristic is
impossible since $-I$ is the only element of order two.
For clarity, at $p=37$ the two exceptional rational isogeny values
$-7\cdot11^3$ and $-7\cdot137^3\cdot2083^3$ are integral
\cite[Theorems~1.10--1.11]{Zyw}. In the present setting
$j(F)$ has a pole at every prime of $z$, since $n\ge11$.

\begin{proposition}[Uniqueness at the lowered level]\label{prop:newforms}
Let $G,p,N_0$ be as in the proof of Proposition~\ref{prop:freypower}.
Assume the conductor calculation there, absolute irreducibility of
$G[p]$ and the existence of a residual newform of weight two,
trivial character and exact level $N_0$ for $G[p]$. Then condition
\textup{(U)} holds.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:newforms}]
The new dimensions at levels $27,54,96,288,864$ are respectively
$1,2,2,5,16$ by the genus formula and oldform multiplicities.
At the other possible levels $3,6,9,18$ the dimensions are zero.
The rational classes of Table~\ref{tab:classesR6} can be checked by
Tate's algorithm or by the conductor tables in~\cite{LMFDB}.
The twist parameters in each row refer to the given curves independently.
\begin{table}[tbp]
\caption{Rational classes and twist parameters at the lowered levels.}
\label{tab:classesR6}
\centering
$\begin{array}{c|l|l}
 N_0&\text{Cremona label}&d\\ \hline
27&27\mathrm a1&1\\
54&54\mathrm a1&1,-3\\
96&96\mathrm a1&1,-1\\
288&288\mathrm a1&1,3\\
288&96\mathrm a1&3,-3\\
288&288\mathrm d1&1\\
864&864\mathrm a1,\ 864\mathrm b1,\ 864\mathrm c1&1,-1,3,-3
\end{array}$
\end{table}
Distinct classes inside the seven-curve list are separated by
Table~\ref{tab:freylevel}. The additional curve $288\mathrm d1$
is $V^2=U^3-9U$, the twist by $3$ of a curve with good reduction
at $3$. Its inertia there has order two. The twists of $96\mathrm a1$
are potentially multiplicative there, and the displayed twists of
$288\mathrm a1$ need ramification index divisible by four for good
reduction, so this additional class is distinct.

For the Frey twist at level $288$ we have $3\nmid z$, as $3\mid z$
would give conductor exponent one. Its discriminant order at three
is $3$ or $9$ and it has potentially good reduction. Any extension
giving good reduction has ramification index $e$ with
$12\mid e\,v_3(\Delta)$, so $4\mid e$. In particular the inertia image
has order divisible by four, by passage to the field of good reduction
over the maximal unramified field. This order is preserved modulo
$p\ge11$ since the finite group has order dividing $24$. This excludes
$288\mathrm d1$.

\paragraph{The four remaining dimensions.}
For the plus quotient of rational relative modular symbols let
$W_N=\ker(T_5^2-13)$ on its dual at level $N$. The exact computation
in \texttt{manin\_864.py} gives
\[
 \begin{array}{c|rrr}
 N&288&432&864\\\hline
 \text{dimension of the plus quotient}&52&76&148\\
 \dim W_N&0&0&4
 \end{array}
 \qquad
 T_5^2=T_7^2=13I\quad\text{on }W_{864}.
\]
On this four-dimensional space $T_5,T_7,T_5T_7$ have trace zero and
$T_5,T_7$ commute. To reproduce the calculation, take generators
$[u,v]$ indexed by $\mathbb P^1(\mathbb Z/N\mathbb Z)$ with relations
\[
 [u,v]+[v,-u]=0,\quad [u,v]=[-u,v],\quad
 [u,v]+[v,-u-v]+[-u-v,u]=0.
\]
For $T_q$ sum the right actions on row vectors of all integral
matrices $\left(\begin{smallmatrix} a&b\\c&d\end{smallmatrix}\right)$
with $a>b\ge0$, $d>c\ge0$, $ad-bc=q$. These are the
Heilbronn--Merel operators on Manin symbols~\cite{Stein}.
The computation uses only rational row operations.

The boundary cannot contribute, since an Eisenstein eigenvalue
at five has the form $\chi_1(5)+5\chi_2(5)$ with both characters
of absolute value one there, and hence has modulus at least four.
All proper divisors of $864$ divide $288$ or $432$, so there is
no old contribution either. By the weight-two modular-symbol
correspondence the four dimensions are new cuspidal eigensystems.
Together with the twelve rational classes this exhausts level $864$.
The four pairs $(a_5,a_7)$ are precisely
$(\pm\sqrt{13},\pm\sqrt{13})$, each with multiplicity one,
by the three trace identities. Each coefficient field is
$\mathbb Q(\sqrt{13})$, since an automorphism fixing $\sqrt{13}$
must fix the entire normalized form by uniqueness of its pair.

If one of these forms were congruent to $G$ at $p\ge11$, at $5$ we
would have $p\mid s^2-13$ with $|s|\le4$ or $s=\pm6$. Thus
$p\in\{13,23\}$. At $7$ the choices $|s|\le5$ or $s=\pm8$ exclude
$23$. These alternatives include multiplicative reduction.

\paragraph{Excluding the ramified coefficient prime.}
Let $\chi$ be the quadratic character of $\mathbb Q(\sqrt3)$, of
conductor $12$. The twist of a form $f$ in these four dimensions
by $\chi$ is a cusp form at level $864$ since $12^2\mid864$.
Indeed the twist is a normalized sum of translates
$f(\tau+a/12)$ weighted by $\chi(a)$. For
$\gamma=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)
\in\Gamma_0(864)$, conjugating the action through a translate replaces
$a$ by $b\equiv aD^2\bmod12$, since $12^2\mid C$. This permutes
the translates without changing their weights, and cuspidality is
preserved. Both $\chi(5)$ and $\chi(7)$ are $-1$. The twisted form
therefore equals the coefficient conjugate of $f$ by the uniqueness
of the joint eigenspace and the first Fourier coefficient.

Modulo the prime above $13$, coefficient conjugation is trivial.
Consequently any absolutely irreducible $G[13]$ affording this
eigensystem has a quadratic self-twist by $\chi$, by equality of
Frobenius traces and Brauer--Nesbitt. An invertible intertwiner
$J$ exists over $\mathbb F_{13}$, since its linear system is defined
there and the nonzero solutions over the algebraic closure are
invertible by irreducibility. In a basis diagonalizing complex
conjugation, $J$ is diagonal since $\chi$ is even. The equality
$\rho(g)J\rho(g)^{-1}=-J$ for $\chi(g)=-1$ forces the two nonzero
diagonal entries to be opposite. All Galois elements thus preserve
the unordered pair of eigenspaces, putting the representation in
a split Cartan normalizer. This is impossible by
\cite[Theorem~1.2]{BDMTV}, since $G$ has nonintegral $j$ and hence
does not have complex multiplication.

It follows that every possible match is a rational form
represented by a member of $\mathcal E$. Existence at $N_0$
is an input. Lemma~\ref{lem:separatetwists} gives uniqueness
among these classes, and the coefficient field $\mathbb Q$
has just one prime over $p$. This proves \textup{(U)}.
\end{proof}

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to develop arguments, search the literature,
prepare arithmetic programs and draft this manuscript. The supporting
calculations include independent CPU and GPU character sums.
The completeness of the conductor tables, the specified external
descent data and the analytic inputs of the companion papers have
not been re-established here. No formal verification is claimed.

\end{document}